\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[numbers,sort&compress]{natbib}

\usepackage{amsmath,amssymb,bm,graphicx,booktabs,multirow,array,xcolor,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\SQIC}{\mathcal{L}_{\mathrm{SQIC}}}
\newcommand{\effDoF}{\mathrm{effDoF}}

\begin{document}

\title{When Do Local Electric-Field-Gradient Readouts Improve Predictions of Ultrafast Molecular Nuclear Forces from Dipole Measurements?}

\author{Rongzhen Dai\\\small Independent Researcher, Yangzhou, Jiangsu, China\\\small ORCID: 0009-0005-7165-0080\\\small \texttt{dairongzhen3@gmail.com}}

\date{\today}

\maketitle
\begin{abstract}
Given a small budget of noisy sub-femtosecond readouts, when do ideal three-axis molecular electric-dipole measurements suffice (relative to a given error tolerance) to predict the first-order bare electronic Coulomb force change $\delta\mathbf{F}_N$ on a target nucleus under fixed-nuclei linear response, and when do local nuclear-site electric-field-gradient (EFG) readouts yield genuine improvements? Within a benchmark of independent zero-mean Gaussian drive coefficients across six converged \texttt{def2-tzvpd} excited-state datasets---para-fluoroaniline ($C_s$), formamide ($C_s$), and \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ ($C_1$), each solved at full TDDFT (PBE, 16 roots) and biorthogonal EOM-EE-CCSD (8 roots) with per-sensor-class absolute noise floors calibrated to $1\%$ of each class's maximum RMS signal---we separate dimensional blind spots from finite-noise amplification over post-turn-off forecast windows of $12\text{--}30\;\mathrm{fs}$ ($60\;\mathrm{fs}$ drive) and $2.2\text{--}5.0\;\mathrm{fs}$ ($1.5\;\mathrm{fs}$ drive). Normalizing four-time three-axis dipole error ($12$ scalar readouts, deterministic timestamps) to total future $^{14}\mathrm{N}$ force variance yields an exact three-way split into budget-intrinsic Eckart--Young tail loss ($\mathrm{EY}_{12}$), dipole-direction misalignment, and detector noise. Two contrasting EOM-8 molecules (both having $16$ active modes) illustrate the mechanism: in formamide, detector noise accounts for $99.8\%$ of residual force-prediction variance ($\mathrm{EY}_{12}=0.122\%$ RMSE), so adding four local $q_{zz}$ readouts leaves observable rank fixed at $12$ ($0.416\%$ noiseless RMSE) while denoising error from $9.77\%$ to $2.98\%$; in \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$, $98.29\%$ of residual force-prediction variance lies in the dipole null space ($\mathrm{EY}_{12}=11.301\%$ RMSE---$92\times$ above formamide's ideal $12$-readout floor vs.\ $1.78\times$ in actual noisy error), so adding four local $q_{xy}$ readouts raises rank from $12$ to $16$ and cuts deterministic noiseless error from $17.20\%$ to $0\%$ ($17.35\%\to 4.59\%$ noisy). Holding total budget equal at $B=16$ integer shots (zero fractional exposures), feasible protocols incorporating local EFG beat the continuous convex lower bound of the unified $14$-timestamp $42$-slot three-axis dipole pool on all three molecules---$6.07\%\to 4.59\%$ on \textit{gauche} ($\ge 1.32\times$), $8.63\%\to 2.84\%$ on para-fluoroaniline ($\ge 3.04\times$), and $6.90\%\to 2.98\%$ on formamide ($\ge 2.31\times$)---and win all $12/12$ partially known-drive benchmarks (Sec.~IV.B). Conversely, on \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8 ($B=16$) under $1.5\;\mathrm{fs}$ preparation with $\tau_G=3\;\mathrm{fs}$ dephasing ($2.2\text{--}5.0\;\mathrm{fs}$ horizon), six-time dipole ($2.92\%$) slightly overtakes four-time hybrid ($2.93\%$), whereas matched $14$-time hybrid ($2.65\%$) still beats the $14$-time dipole bound ($2.77\%$). Truncation dependence (formamide PBE 8/12/16 null shares $15.35\%/98.18\%/98.60\%$), unknown shared $\pm 1\;\mathrm{as}$ clock jitter (raising optimal linear force-prediction RMSE on \textit{gauche} hybrid from $0\%$ to $3.11\%$ at zero detector noise), and physical Cartesian EFG scales ($31.9\text{--}247.7\;\mathrm{Hz}$, characteristic $50\;\mathrm{as}$ spin phase $\sim 7.8\times 10^{-14}\;\mathrm{rad}$) frame this study strictly as a theoretical benchmark of ideal local field readouts rather than an experimentally validated nuclear-spin or far-field-radiative protocol.
\end{abstract}

\section{Introduction}

Attosecond spectroscopy and broadband coherent excitation prepare electronic superpositions in polyatomic molecules~\cite{Calegari2014,Kraus2015,Kuleff2014}, generating time-varying bare electronic Coulomb forces on nuclei prior to and during nuclear wavepacket decoherence~\cite{Vacher2017,Arnold2017}. Whenever observation resources are scarce, a concrete goal-oriented experimental design question~\cite{Chaloner1995,Attia2018} arises: given a finite budget of noisy scalar readouts acquired inside a sub-femtosecond window after excitation, \emph{when do ideal three-axis molecular electric-dipole measurements suffice (up to detector SNR) to predict the future bare Coulomb force on a target nucleus, when do dipole records suffer dimensional blind spots or severe noise amplification that local nuclear-site electric-field-gradient (EFG) readouts mitigate, and how do nonuniform timing, hardware noise floors, integer shot costs, partial drive knowledge, and decoherence govern optimal decisions?}

This question sits at the intersection of four domains. First, band-limited prolate spheroidal (Slepian) theory~\cite{Slepian1961,Landau1961,Slepian1978}, nonuniform band-limited distortion tradeoffs~\cite{Mohammadi2014}, Fisher-information smart sampling~\cite{Bolzonello2024}, goal-oriented Bayesian optimal experimental design and low-rank posterior approximation~\cite{Chaloner1995,Spantini2017,Attia2018,Wu2023}---where trace-based A-optimal target-variance objectives (e.g.,~\cite{Attia2018}) can diverge in channel ranking from log-determinant D-optimal information-gain objectives (e.g.,~\cite{Wu2023}) and low-rank goal-oriented posterior projections~\cite{Spantini2017}---and control-theoretic functional observability~\cite{Montanari2022,Zhang2025} provide the general mathematical framework for target-specific sensor placement. Second, semi-local time-dependent density functional theory (TDDFT, e.g., PBE~\cite{Perdew1996}) exhibits $0.5\text{--}1.0\;\mathrm{eV}$ excitation-energy shifts and near-degenerate subspace rotations (quantifiable via eigenvector perturbation bounds~\cite{Davis1970}) relative to biorthogonal equation-of-motion coupled-cluster singles and doubles (EOM-EE-CCSD)~\cite{Stanton1993,Krylov2008}, motivating state-label-free, biorthogonal-invariant response formulations~\cite{Coriani2012}. Third, recent ultrafast studies analyze how transition dipoles filter the observable frequency content of molecular charge migration~\cite{Dubey2026} and how site-selective ultrashort X-ray probes can track local electronic coherence in polyatomic molecules~\cite{Schwickert2022}. Because ideal three-axis dipole sensing yields at most $3K_t$ scalar readouts across $K_t$ timestamps, molecular symmetry and excited-state structure create an operational separation among budget-intrinsic Eckart--Young loss, dipole-direction misalignment, and finite-noise SNR limits. Fourth, realistic experiments confront fixed absolute noise floors, discrete integer shot costs, partial drive knowledge, attosecond gating/jitter, ensemble orientation spread, and $3\text{--}6\;\mathrm{fs}$ nuclear dephasing~\cite{Vacher2017,Arnold2017}. We do not claim novelty for the underlying linear-algebraic or Bayesian-OED machinery~\cite{Spantini2017,Attia2018,Wu2023,Montanari2022,Zhang2025,Mohammadi2014,Bolzonello2024}; rather, we establish the concrete molecular-physics mechanisms, $92\times$ cross-molecule contrasts, subspace-filtering boundaries, and equal-budget shrinkage regimes that emerge on converged \textit{ab initio} excited-state transition densities.

Because direct nuclear-spin precession from sub-kilohertz EFG transients sets a negligible characteristic phase scale over $50\;\mathrm{as}$ ($\sim 7.8\times 10^{-14}\;\mathrm{rad}$; Sec.~V), and because our primary dipole benchmark measures gate-averaged molecular dipole components $\bm{\mu}(t)$ rather than $\omega^2$-weighted transverse far-field radiation, this study serves strictly as a \emph{theoretical benchmark of ideal molecular-dipole and local-EFG readouts} under weak-field linear response. We establish six main results:
\begin{enumerate}
\item \emph{Three-way total-variance decomposition, same-rank denoising vs.\ dimensional blind spots, and $14$-timestamp equal-budget bounds (Sec.~IV.A, Fig.~\ref{fig:centerpiece}):} At four deterministic timestamps ($12$ three-axis dipole readouts, $1\%$ per-class absolute noise), normalizing prediction risk to total future-force variance distinguishes mechanical changes when adding four local readouts ($12\to 16$) from equal-budget ($B=16$ integer shots) performance. In formamide EOM-8 ($16$ active modes, $\mathrm{EY}_{12}=0.122\%$ RMSE), adding four $q_{zz}$ readouts leaves observable rank fixed at $12$ ($0.416\%$ noiseless RMSE) while cutting noisy error from $9.77\%$ to $2.98\%$ (\emph{same-rank denoising}; PBE 8/12/16 truncations shift null share across $15.35\%/98.18\%/98.60\%$). In $C_1$ \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8 (also $16$ active modes), $\mathrm{RMSE}_{\min}(r\le 12)\ge\mathbf{11.301\%}$ ($92\times$ formamide's ideal floor vs.\ $1.78\times$ in actual noisy error, $17.35\%$ vs.\ $9.77\%$) with $98.29\%$ of residual variance in the dipole null space. At equal $B=16$ integer shots, feasible local-EFG protocols beat the continuous convex lower bound of the unified $14$-timestamp $42$-slot pure-dipole pool on all three molecules---$6.07\%\to 4.59\%$ on \textit{gauche} ($\ge 1.32\times$), $8.63\%\to 2.84\%$ on para-fluoroaniline (PFA, $\ge 3.04\times$), and $6.90\%\to 2.98\%$ on formamide ($\ge 2.31\times$). Conversely, under $1.5\;\mathrm{fs}$ broadband preparation with in-drive Volterra decoherence ($\tau_G=3\;\mathrm{fs}$, null share $0.0034\%$), six-time dipole ($2.924\%$) slightly overtakes four-time branch-and-bound-certified hybrid ($2.930\%$, optimality gap $\le 0.0008$ percentage points [pp]), whereas matched multi-grid hybrid regains the lead on $6$-, $8$-, and $14$-time grids ($2.652\%$ vs.\ $2.768\%$ dipole bound at $14$-time, $\ge 1.04\times$).
\item \emph{Partially known-drive sensing and atomic-orbital-invariant operator-perturbation bounds (Sec.~IV.B, Fig.~\ref{fig:knowndrive}, Table~\ref{tab:knowndrive}):} Under both uncertain drive calibration (Regime~A) and atomic-orbital (AO) basis-invariant operator-perturbation uncertainty measured in the overlap metric $\Tr(S^{-1}\hat{A}S^{-1}\hat{B})$ (Regime~B), feasible $16$-shot protocols incorporating local EFG beat both the three-grid ($4$-, $6$-, and $8$-time) dipole lower bound ($\mathrm{LB}_{3g}$) and the unified $14$-timestamp dipole lower bound ($\mathrm{LB}_{14t}$) across all $12/12$ conditions ($\ge 1.11\text{--}2.11\times$ in Regime~A; $\ge 1.45\text{--}2.52\times$ in Regime~B). All $12/12$ three-grid dipole and local winners are confirmed by direct Monte Carlo sampling (Supplemental Table~S3, $|z|\le 2.104$), alongside explicit instances where trace-based RMSE and log-determinant conditional mutual information (CMI) diverge in channel ranking~\cite{Attia2018}.
\item \emph{Near-dark-state elimination and biorthogonal-invariant $S^2$ polarization complementarity (Sec.~IV.A, Fig.~\ref{fig:centerpiece}(d)):} Within the diagonal mode decomposition (finite-window cross-terms $+2.14\%$ and $+3.99\%$), local $q_{zz}$ removes \textbf{$97.76\%$} (EOM-4 of $8$-root PFA) and \textbf{$95.88\%$} (EOM-2 of $8$-root formamide) of each near-dark state's dipole-missed residual force. Across $200$ $S^2$ pure-E1 polarizations at weak-field biorthogonal norm $\|\mathbf{c}^{(1)}\|_{\mathrm{biorth}}=0.01$ (invariance $<5\times 10^{-9}$), selecting the best of the four weaker EFG components per polarization outperforms the strongest single component over $91.0\%$ (PFA), $80.5\%$ (formamide), and $97.5\%$ (\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$).
\item \emph{End-anchored paired timing convergence under deterministic timestamps (Sec.~IV.C, Fig.~\ref{fig:timing}, Table~\ref{tab:baselines}):} Independent optimization of pure Slepian mutual information, Slepian A-optimal distortion~\cite{Mohammadi2014}, prior-band pair Fisher D-optimality~\cite{Bolzonello2024}, and spectral-quadrature information criterion (SQIC) over $[1.25,2.00]\;\mathrm{fs}$ ($t_1=2.000\;\mathrm{fs}$ fixed, spacing $\ge 50\;\mathrm{as}$) clusters within $\sim 12\;\mathrm{as}$ around the same end-anchored paired layout, beating band-optimized uniform spacing ($\Delta t=0.169\;\mathrm{fs}$) by $1.04\text{--}2.62\times$ across all six datasets ($1.42\text{--}2.62\times$ EOM-8) and outperforming $1{,}000$ random schedules on $5/6$ datasets for pure Slepian ($4/6$ for full SQIC).
\item \emph{Discrete integer-shot hardware allocations and certified cost budgets (Secs.~IV.D--E, Figs.~\ref{fig:alloc_s2}--\ref{fig:cost}):} Enforcing strictly non-negative integer $16$-shot vectors (zero fractional exposures; rank $16$ on PFA and \textit{gauche}, rank $14$ on formamide) confirms the $B=16$ allocation profile and hardware-noise crossover thresholds ($\eta_{\mathrm{hw}}^*=0.397/0.374$ on formamide). Open-channel convex branch-and-bound certifies all $12$ PFA cost budgets at total cost $C_{\mathrm{tot}}=32$ within $\mathrm{gap}\le 0.0010$ pp, showing hybrid allocations beating pure EFG and pure dipole across EFG-to-dipole cost ratios $\kappa\in\{1,2,4,8,16\}$ under fixed absolute noise ($3.81\%$ at $\kappa=8$, $6.54\%$ at $\kappa=16$).
\item \emph{Clock jitter, physical EFG scales, full-space multipole filtering, and Volterra predictor collapse (Secs.~III, IV.F, V):} Unknown shared $\pm 1\;\mathrm{as}$ clock jitter raises optimal linear RMSE on \textit{gauche} $4\times 4$ hybrid from $0\%$ to $3.11\%$ at zero detector noise ($4.59\%\to 4.98\%$ at $1\%$ noise); Cartesian EFG frequencies ($197.6, 247.7, 31.9\;\mathrm{Hz}$) confirm ideal-readout benchmark scope; under $1.5\;\mathrm{fs}$ Volterra preparation ($73.1\%$ spectral energy above $10.5\;\mathrm{eV}$), uncalibrated frozen undamped predictors collapse to $62.1\%\text{--}194.7\%$ across both per-slot and per-class-maximum noise calibrations (and cross-method PBE$\to$EOM transfer without re-calibration collapses to $105.2\%\text{--}202.9\%$); and full-space analytical Gaussian multipole moments ($l=0$ exact to $<10^{-12}\%$) quantify low-energy subspace filtering ($34.22\%\to 0.316\%$ PFA, $1.15\%\to 0.0145\%$ formamide, $0.191\%\to 0.0036\%$ \textit{gauche}).
\end{enumerate}

Static ground-state correlation cancellation and truncation-sensitive dynamic cancellation are reserved for dedicated studies, while conventional high-order Coulomb multipole convergence ($l=0\text{--}12$) is documented concisely as a forward-model boundary.

\section{Theoretical Framework and Exact Analytical Properties}

\subsection{State-Label-Free, Biorthogonal-Invariant Forward Models and Goal-Oriented Metrics}

We analyze weak-field linear response in the biorthogonal EOM-EE-CCSD representation~\cite{Stanton1993,Krylov2008}, where singlet root $n\in\{1,\dots,N_{\mathrm{roots}}\}$ has frequency $\omega_n = E_n/\hbar$ and right/left one-particle transition density matrices $\mathbf{D}^{(0n)},\mathbf{D}^{(n0)}$ (in Hermitian TDDFT, raw transition densities are adjoints $\mathbf{D}^{(n0)}=(\mathbf{D}^{(0n)})^\dagger$, so for real-symmetric AO operators their symmetrized real projections coincide, whereas in non-Hermitian EOM-CCSD $\mathbf{D}^{(0n)}$ and $\mathbf{D}^{(n0)}$ are not elementwise adjoints). For our \emph{real-symmetric electrostatic one-body AO operators} $\hat{O}_\alpha\in\{\hat{\mu}_a,\hat{q}_m,\hat{F}_{N,a}\}$ and $\hat{V}_{\mathrm{src}}$ (with real transition elements in the real-valued AO basis; general complex Hermitian operators such as Pauli $\sigma_y,\sigma_x$ do not obey this real symmetrization), the phase- and biorthogonal-scaling-invariant transition weight is
\begin{equation}
W_n^{(\alpha,\mathrm{src})} = \frac{1}{2}\!\left(O_{\alpha,0n}V_{n0} + V_{0n}O_{\alpha,n0}\right),
\label{eq:biorth_weight}
\end{equation}
which is identically invariant under arbitrary biorthogonal gauge rescaling $\mathbf{D}^{(0n)}\to c_n\mathbf{D}^{(0n)}$, $\mathbf{D}^{(n0)}\to c_n^{-1}\mathbf{D}^{(n0)}$ whenever $\hat{O}_\alpha$ and $\hat{V}_{\mathrm{src}}$ are defined independently of excited-state normalizations.

\emph{Model~I (Broadband $60\;\mathrm{fs}$ harmonic drive, post-turn-off observation):} For cross-molecule benchmarking, $u(s)=\sum_{k=1}^{K_{\mathrm{dim}}} y_k \phi_k(s)$ spans $s\in[-T,+T]$ ($T=30.0\;\mathrm{fs}$, duration $60\;\mathrm{fs}$), using $\cos^2$-windowed harmonics $h_m = m\pi/T$ whitened by $Q^{-1/2}$. Our primary three-molecule comparison uses a \emph{unified} $K_{\mathrm{dim}}=196$ basis ($m=58\text{--}155$, $4.00\text{--}10.68\;\mathrm{eV}$) with independent zero-mean Gaussian drive coefficients $y\sim\mathcal{N}(0,\Sigma_y)$ ($\Sigma_y = \sigma_y I_{196}$, $\sigma_y = F_{\mathrm{ref}}/(K_{\mathrm{dim}}+2)$, $F_{\mathrm{ref}}=4.4311\;\mathrm{fs}$); auxiliary attosecond stress comparisons on para-fluoroaniline retain $K_{\mathrm{dim}}=134$ ($4.00\text{--}8.55\;\mathrm{eV}$). All observation times $t\in[1.25,2.00]\;\mathrm{fs}$ and future horizons ($12\text{--}30\;\mathrm{fs}$ or $2.2\text{--}5.0\;\mathrm{fs}$) are measured \emph{after} turn-off ($t_{\mathrm{abs}}=T+t$). Each integer shot is modeled as an independent repeated preparation of the same unknown drive realization $y$ with independent additive Gaussian detector noise $\bm{\epsilon}\sim\mathcal{N}(0,\Sigma_\epsilon)$, so allocating shots across candidate timestamps separated by less than the $50\;\mathrm{as}$ boxcar exposure (e.g., $9.444\;\mathrm{as}$ minimum gap inside the $14$-timestamp pool) corresponds to separate repeated shots rather than overlapping simultaneous gates. Primary benchmarks evaluate \emph{ideal gate-averaged molecular dipole components} $\bm{\mu}(t)$ and local EFG components at deterministic timestamps ($\tau_{\mathrm{ex}}=0.05\;\mathrm{fs}$, zero timing jitter; explicit unknown $\pm 1\;\mathrm{as}$ to $\pm 25\;\mathrm{as}$ jitter and $\omega^2$-weighted far-field radiation are evaluated separately in Secs.~IV.A, IV.C, and~IV.F):
\begin{equation}
z_\alpha(t) = 2\operatorname{Re}\!\sum_{n=1}^{N_{\mathrm{roots}}} W_n^{(\alpha,\mathrm{src})}\sinc\!\left(\frac{\omega_n\tau_{\mathrm{ex}}}{2\pi}\right)e^{-i\omega_n(T+t)} B_{n\cdot} y,
\label{eq:forward_model1}
\end{equation}
with $B_{n\cdot}=(-i/\hbar)\int_{-T}^{T}e^{i\omega_n s}\bm{\phi}^\top(s)\,ds$ evaluated analytically. Per-sensor-class fixed absolute noise floors in Model~I are calibrated per molecule as $1\%$ of the class-maximum signal standard deviation averaged over $16$ uniform reference timestamps in $[1.25,2.00]\;\mathrm{fs}$ ($\sigma_\mu^{\mathrm{abs}}=0.01\max_{a}\overline{\mathrm{RMS}}(\mu_a)$, $\sigma_q^{\mathrm{abs}}=0.01\max_{m}\overline{\mathrm{RMS}}(q_m)$, tabulated in Supplemental Table~S6; cross-molecule unified hardware floors are tested separately in Sec.~IV.D).

\emph{Model~II (Ultrafast $1.5\;\mathrm{fs}$ broadband drive with full in-drive Volterra decoherence):} To test coherent preparation when $\tau_G=3\text{--}6\;\mathrm{fs}\ll 60\;\mathrm{fs}$~\cite{Vacher2017,Arnold2017}, we construct a unified ultrafast pulse basis on $s\in[0,T_{\mathrm{drv}}]$ ($T_{\mathrm{drv}}=1.5\;\mathrm{fs}$) from $32$ $\sin^2$-windowed Gaussian sub-pulses orthonormalized via $256$-node Gauss--Legendre SVD at threshold $10^{-6}\sigma_1$, retaining $K_{\mathrm{eff}}=27$ orthonormal modes ($\sigma_{27}/\sigma_1=2.48\times 10^{-6}$, $\sigma_{28}/\sigma_1=9.88\times 10^{-7}$, $\Sigma_y=I_{27}/27$). Direct Parseval integration ($\int|\hat{\Phi}|^2=0.9999997$) shows $17.91\%$ of spectral energy in $[3.5,10.5]\;\mathrm{eV}$ and $12.80\%$ in $[4.5,9.5]\;\mathrm{eV}$ ($8.97\%$ below $3.5\;\mathrm{eV}$, $73.12\%$ above $10.5\;\mathrm{eV}$), an explicit 8-root truncation caveat (Sec.~V). Decoherence kernel $g_n(\Delta t)$ (Gaussian, exponential, or mode-selective $\tau_n=\tau_0(5.5\;\mathrm{eV}/E_n)^2$) acts continuously \emph{during} and \emph{after} excitation with point-sampled readouts under two explicitly distinguished undamped $1\%$ noise calibrations: Model~II(a) sets a per-class-maximum floor ($1\%$ of the undamped four-time class-maximum RMS across $\mathbf{t}_4$, used in Fig.~\ref{fig:centerpiece}(c) and as a sensitivity track in Fig.~\ref{fig:volterra}(b)), whereas Model~II(b) fixes each slot's noise at $1\%$ of its own undamped RMS across damping strengths (used in Fig.~\ref{fig:volterra}(b) primary bars and Table~S3 rows~13--16; Table~S6):
\begin{equation}
B_{nk}(t_{\mathrm{abs}}) = -\frac{i}{\hbar}\int_{0}^{T_{\mathrm{drv}}} g_n(t_{\mathrm{abs}}-s)\,e^{-i\omega_n(t_{\mathrm{abs}}-s)}\phi_k(s)\,ds.
\label{eq:volterra}
\end{equation}

For single-drive readouts $\mathbf{z}=Hy+\bm{\epsilon}$ with mutually independent zero-mean Gaussian drive coefficients $y\sim\mathcal{N}(0,\sigma_y I)$ and detector noise $\bm{\epsilon}\sim\mathcal{N}(0,\Sigma_\epsilon)$ (Gaussianity ensures that the linear MMSE estimator is globally MMSE-optimal across all measurable decoders and yields exact log-determinant mutual information, whereas second moments alone guarantee only optimal \emph{linear} risk) and future-force Gram matrix $G_{\mathrm{tar}}=L_{\mathrm{eff}}^\top L_{\mathrm{eff}}$ ($V_{\mathrm{tar}}=\sigma_y\Tr G_{\mathrm{tar}}$), exact MMSE relative RMSE decomposes into a \emph{zero-noise structural null-space floor} and a \emph{finite-noise SNR penalty}:
\begin{align}
\mathrm{RMSE}_{\mathrm{rel}}(H,\Sigma_\epsilon) &= \Big[1 - \frac{\sigma_y^2}{V_{\mathrm{tar}}}\Tr\!\big((H G_{\mathrm{tar}} H^\top) \nonumber\\
&\quad\times (\sigma_y H H^\top + \Sigma_\epsilon)^{-1}\big)\Big]^{1/2},
\label{eq:mmse_risk}\\
\mathrm{RMSE}_{\mathrm{null}}(H) &= \lim_{\Sigma_\epsilon\to 0}\mathrm{RMSE}_{\mathrm{rel}} \nonumber\\
&= \Big[1 - \frac{\Tr(V_H^\top G_{\mathrm{tar}} V_H)}{\Tr G_{\mathrm{tar}}}\Big]^{1/2} \nonumber\\
&\ge \mathrm{RMSE}_{\mathrm{EY}}(r) = \Big[\frac{\sum_{j>r}\lambda_j(G_{\mathrm{tar}})}{\Tr G_{\mathrm{tar}}}\Big]^{1/2},
\label{eq:mmse_null}
\end{align}
where $\Sigma_\epsilon\succ 0$ (with the zero-noise limit taken along a positive-definite sequence $\Sigma_\epsilon=\epsilon\Sigma_0$, $\Sigma_0\succ 0$), the columns of $V_H$ form an orthonormal SVD basis for $\mathrm{row}(H)$ (singular values $>10^{-12}\sigma_1$, rank $\le r$) and $\lambda_1\ge\lambda_2\ge\cdots\ge 0$ are the ordered eigenvalues of $G_{\mathrm{tar}}$. By the Eckart--Young--Mirsky theorem---closely related to optimal low-rank goal-oriented approximations~\cite{Spantini2017} and target-state functional observability~\cite{Montanari2022,Zhang2025}---$\mathrm{RMSE}_{\mathrm{EY}}(r)$ sets a universal zero-noise floor for \emph{any} $r$ linear scalar readouts, independent of timestamps or sensor orientations (bounding only $r$ readouts, not uniqueness at higher $r$). Normalizing to total future-force variance yields an exact \emph{three-way total-variance decomposition} of Eq.~\eqref{eq:mmse_risk}:
\begin{align}
\mathrm{RMSE}_{\mathrm{rel}}^2 &= \underbrace{\mathrm{RMSE}_{\mathrm{EY}}(r)^2}_{\text{budget-intrinsic tail}} \nonumber\\
&\quad + \underbrace{\big[\mathrm{RMSE}_{\mathrm{null}}(H)^2 - \mathrm{RMSE}_{\mathrm{EY}}(r)^2\big]}_{\text{sensor-direction misalignment}} \nonumber\\
&\quad + \underbrace{\big[\mathrm{RMSE}_{\mathrm{rel}}(H,\Sigma_\epsilon)^2 - \mathrm{RMSE}_{\mathrm{null}}(H)^2\big]}_{\text{finite-noise SNR penalty}},
\label{eq:threeway_var}
\end{align}
which directly diagnoses experimental bottlenecks relative to achieving strictly better than a target error tolerance $\epsilon_{\mathrm{tar}}$ within the Gaussian linear-response model: (i)~whenever $\epsilon_{\mathrm{tar}}\le\mathrm{RMSE}_{\mathrm{EY}}(r)$, no redistribution of $r$ linear readouts can strictly achieve $\epsilon_{\mathrm{tar}}$ (holding the model and target fixed, increasing $r$ is necessary though not automatically sufficient); (ii)~when $\mathrm{RMSE}_{\mathrm{EY}}(r)<\epsilon_{\mathrm{tar}}\le\mathrm{RMSE}_{\mathrm{null}}(H)$, denoising the current fixed readout matrix cannot strictly reach $\epsilon_{\mathrm{tar}}$, so one must redesign timestamps, sensor orientations, or complementary local modalities (noting that hardware-accessible channels need not reach the ideal $\mathrm{RMSE}_{\mathrm{EY}}(r)$ floor); and (iii)~when $\epsilon_{\mathrm{tar}}>\mathrm{RMSE}_{\mathrm{null}}(H)$, uniformly lowering all detector noises at known timestamps with no other error sources can strictly achieve $\epsilon_{\mathrm{tar}}$ (if unknown timing error is present, $\mathrm{RMSE}_{\mathrm{null}}(H)$ is replaced by the corresponding jitter-limited linear floor)---for example, on formamide EOM-8, detector noise accounts for $99.82\%$ of residual variance, yet a $0.30\%$ target lies in regime~(ii) and cannot be reached by denoising alone because $\mathrm{RMSE}_{\mathrm{null}}(H)=0.416\%$. The ratio $f_{\mathrm{null}}=\mathrm{RMSE}_{\mathrm{null}}^2/\mathrm{RMSE}_{\mathrm{rel}}^2$ measures the fraction of \emph{residual} force-prediction variance (not total force variance) in the readout null space, while $1-f_{\mathrm{null}}$ is recoverable in principle by lowering detector noise.

Under \emph{Regime~A} (known nominal drive $y=y_{\mathrm{nom}}+\delta y$ with independent Gaussian calibration error $\delta y\sim\mathcal{N}(0,\sigma_{\mathrm{rem}}I)$, $\sigma_{\mathrm{rem}}=\alpha^2\sigma_y$, constant full-signal $\Sigma_\epsilon$, normalized to unconditional total force variance $V_{\mathrm{tar}}=\sigma_y\Tr G_{\mathrm{tar}}$), the exact relative RMSE is
\begin{align}
\mathrm{RMSE}_{\mathrm{rel}}^{(A)} &= \Big[\alpha^2 - \frac{\sigma_{\mathrm{rem}}^2}{V_{\mathrm{tar}}}\Tr\!\big((H G_{\mathrm{tar}} H^\top) \nonumber\\
&\quad\times (\sigma_{\mathrm{rem}} H H^\top + \Sigma_\epsilon)^{-1}\big)\Big]^{1/2},
\label{eq:regimeA_exact}
\end{align}
which reduces identically to $\alpha$ at zero measurements ($H=0$). Under \emph{Regime~B} (a $98\%$-known uniform E1 drive $y_1$ with $\alpha_{\mathrm{E1}}=2\%$ plus an independent Gaussian unknown non-E1 drive $y_2$ parameterized by a prior-specified future-force variance share $f_{\mathrm{mult}}\in\{25\%,50\%\}$, a model prior rather than the physical far-field energy ratio of the 18-point source), we enforce both AO-basis and biorthogonal-scaling invariance by projecting $\hat{V}_{\mathrm{src}}$ \emph{directly in fixed finite Hermitian AO operator space} via the basis-invariant $S^{-1}$-metric Hilbert--Schmidt inner product $\langle \hat{A},\hat{B}\rangle_{S^{-1}}=\Tr(S^{-1}\hat{A}S^{-1}\hat{B})=\Tr[(S^{-1/2}\hat{A}S^{-1/2})(S^{-1/2}\hat{B}S^{-1/2})]$ onto $\mathrm{span}\{S,\hat{\mu}_x,\hat{\mu}_y,\hat{\mu}_z\}$, yielding $\hat{V}_{\mathrm{src}}-c_0 S = \hat{V}_{\mathrm{E1}}^{(\mathrm{AO})} + \hat{V}_{\mathrm{non\text{-}E1}}^{(\mathrm{AO})}$. The resulting non-E1 AO norm fractions (relative to $\|\hat{V}_{\mathrm{src}}-c_0 S\|_{S^{-1}}$) are \textbf{$90.57\%$}, \textbf{$93.68\%$}, and \textbf{$95.59\%$} across the three molecules (matching L\"owdin orthogonalized projections to $<10^{-11}$ and invariant under random invertible AO basis transforms $T$ to $<10^{-10}$); note that this finite-AO-space least-squares projection depends on coordinate-origin convention and is distinct from point Taylor multipole coefficients at $^{14}\mathrm{N}$ (where PFA's local dipole field is $\sim 10^{-20}$ while the global AO fit carries $\sim 10^{-6}$ dipole coefficients). Setting dimensionless variance scales $s_1^{\mathrm{tot}}=(1-f_{\mathrm{mult}})/\Tr G_{11}$, $s_2^{\mathrm{tot}}=f_{\mathrm{mult}}/\Tr G_{22}$ ($V_{\mathrm{total}}=1$, with per-class $1\%$ absolute noise recalibrated to the full dual-drive signal at each $f_{\mathrm{mult}}$, so Table~S6's single-drive Hz/a.u.\ floors do not apply unchanged to Regime~B), $s_{1,\mathrm{rem}}=\alpha_{\mathrm{E1}}^2 s_1^{\mathrm{tot}}$, $s_{2,\mathrm{rem}}=s_2^{\mathrm{tot}}$, $S_{zz}=s_{1,\mathrm{rem}}H_1H_1^\top+s_{2,\mathrm{rem}}H_2H_2^\top+\Sigma_\epsilon$, and exact posterior cross-Gram $G_{12}=\frac{1}{T_2-T_1}\int_{T_1}^{T_2}F_1^\top(t)F_2(t)\,dt$ gives
\begin{align}
\mathrm{RMSE}_{\mathrm{rel}}^{(B)} &= \Big[s_{1,\mathrm{rem}}\Tr G_{11}+s_{2,\mathrm{rem}}\Tr G_{22} \nonumber\\
&\quad - \Tr\!\big(S_{zz}^{-1}\big[s_{1,\mathrm{rem}}^2 H_1 G_{11}H_1^\top + s_{2,\mathrm{rem}}^2 H_2 G_{22}H_2^\top \nonumber\\
&\quad + s_{1,\mathrm{rem}}s_{2,\mathrm{rem}}(H_1 G_{12}H_2^\top \nonumber\\
&\quad + H_2 G_{12}^\top H_1^\top)\big]\big)\Big]^{1/2}.
\label{eq:regimeB_exact}
\end{align}
Under random biorthogonal rescaling $c_n\in[0.1,10]$, Eq.~\eqref{eq:regimeB_exact} is invariant to $<2\times 10^{-9}$ percentage points across all three molecules.

For each of the three fixed dipole grids ($4\mathrm{t}$ paired, $3\times 6$ dipole, and $2\times 8$ \texttt{viewY}) as well as their unified $14$-timestamp $42$-slot three-axis dipole pool ($\mathbf{t}_{14}=\mathbf{t}_4\cup\mathbf{t}_6\cup\mathbf{t}_8$, which also opens all three axes on the $8\mathrm{t}$ timestamps), operator convexity of $M(n)^{-1}$ yields feasible non-negative integer allocations ($n_i\in\mathbb{Z}_{\ge 0}$, $\sum_i n_i=16$) and a KKT dual continuous lower bound over $\{n\ge 0,\,\sum_i n_i=16\}$ (verified against \texttt{SLSQP} to $<2\times 10^{-3}$ percentage points, Supplemental Sec.~S1.G). Enlarging the candidate pool makes the exact minimum non-increasing (making $\mathrm{LB}_{14t}$ a stronger pure-dipole competition bound than the three-grid envelope $\mathrm{LB}_{3g}=\min(\mathrm{LB}_{4t},\mathrm{LB}_{6t},\mathrm{LB}_{8t})$, although separate numerical dual lower bounds can differ by $\sim 10^{-5}$ pp when the optimum already lies on a sub-grid). Whenever a feasible local protocol lies strictly below $\mathrm{LB}_{14t}$, it excludes every $16$-shot integer pure-dipole allocation on the $42$-slot pool (without certifying integer global optimality or arbitrary continuous sampling times). Alongside A-optimal RMSE (trace of posterior covariance $\Sigma_{F|\mathbf{z}}$~\cite{Attia2018}), we evaluate the D-optimal $1\%$-resolution future-force conditional mutual information (cf.\ goal-oriented OED formulations~\cite{Attia2018,Wu2023}) conditioned on the known nominal drive record $\mathrm{drive}_{\mathrm{nom}}$ and the $12$-readout dipole record $\mathbf{z}_{\mathrm{dip}}$ (given the exact true drive realization, deterministic linear response would leave zero additional information),
\begin{align}
&I_{1\%}(\mathbf{F}_{\mathrm{fut}}+\bm{\zeta};\,\mathbf{z}_{\mathrm{EFG}}\mid\mathrm{drive}_{\mathrm{nom}},\mathbf{z}_{\mathrm{dip}}) \nonumber\\
&\quad = \frac{1}{2}\log_2\frac{\det(\Sigma_{F|\mathrm{dip}}+\tau_F^2 I)}{\det(\Sigma_{F|\mathrm{dip,EFG}}+\tau_F^2 I)},
\label{eq:cmi_1pct}
\end{align}
with $\tau_F=0.01\sqrt{V_{\mathrm{tar}}}$, explicitly distinguishing trace (RMSE) from log-determinant (CMI) rankings~\cite{Attia2018}.

\subsection{Exact Sampling, Gating, and Orientation Identities}

Six analytical identities verified symbolically in SymPy and to $40\text{--}50$ digits in \texttt{mpmath} (proofs in Supplemental Sec.~S1) frame our timing and stress analyses:

\textbf{Theorem 1 (Single-mode phase-Gram spectrum).} \textit{For timestamps $\mathbf{t}=\{t_1,\dots,t_{K_t}\}$ and array factor $A_{\mathbf{t}}(\Omega)=\frac{1}{K_t}\sum_{j=1}^{K_t}e^{i\Omega t_j}$, the normalized $2\times 2$ quadrature Gram matrix $G(\omega)$ satisfies $\Tr G(\omega)=1$, $\det G(\omega)=\frac{1}{4}(1-|A_{\mathbf{t}}(2\omega)|^2)$, and $\lambda_{\min}(G(\omega))=\frac{1}{2}(1-|A_{\mathbf{t}}(2\omega)|)$.}

\textbf{Theorem 2 (Two-time minimax separation).} \textit{For $K_t=2$ on any non-degenerate positive energy band $0<E_{\min}<E_{\max}$, the unique global separation $\Delta t>0$ minimizing $\max_{E\in[E_{\min},E_{\max}]}|A_2(2\omega)|$ is the first-lobe spacing}
\begin{align}
\Delta t_2^* &= \frac{h}{2(E_{\min}+E_{\max})}, \nonumber\\
\max_{E\in[E_{\min},E_{\max}]}|A_2| &= \cos\!\left(\frac{\pi E_{\min}}{E_{\min}+E_{\max}}\right) \nonumber\\
&= \sin\!\left(\frac{\pi(E_{\max}-E_{\min})}{2(E_{\min}+E_{\max})}\right),
\label{eq:thm2}
\end{align}
\textit{giving $\Delta t_2^*=0.179812\;\mathrm{fs}$ ($\max_E|A_2|\approx 0.4601$, strictly $\le 0.4601$) on $[4.0,7.5]\;\mathrm{eV}$ and $0.147702\;\mathrm{fs}$ ($\max_E|A_2|\approx 0.5320$, strictly $\le 0.5321$) on $[4.5,9.5]\;\mathrm{eV}$ (every higher admissible lobe $k\ge 1$ achieves strictly larger $\sin[(2k+1)\pi(E_{\max}-E_{\min})/(2(E_{\min}+E_{\max}))]$; Supplemental Sec.~S1.B).} Notably, Mohammadi and Marvasti~\cite{Mohammadi2014} (Lemma~1, Eq.~(22) at $m_2=1$) previously derived this identical spacing $\Delta t_2^*=h/[2(E_{\min}+E_{\max})]$ as the minimum zero-correlation separation for periodic bandpass signals; Theorem~2 proves its global minimax phase-Gram equivalence on a short non-periodic window.

\textbf{Theorem 3 (Two-mode confounder aliasing).} \textit{The $2\times 2$ cross-Gram block $C_{ab}$ between $\omega_a,\omega_b$ has exact singular values $\sigma_{\pm}(C_{ab})=\frac{1}{2}\big|\,|A_{\mathbf{t}}(\omega_a-\omega_b)|\pm|A_{\mathbf{t}}(\omega_a+\omega_b)|\,\big|$ and $\|C_{ab}\|_F^2=\frac{1}{2}(|A_{\mathbf{t}}(\omega_a-\omega_b)|^2+|A_{\mathbf{t}}(\omega_a+\omega_b)|^2)$.}

\textbf{Theorem 4 (Radiative $\omega^2$ gain vs.\ Gaussian gate crossover).} \textit{In the far-field radiative channel $E_{\mathrm{rad}}\propto\omega^2\mu$ (distinct from the unweighted molecular dipole $\bm{\mu}(t)$ in primary benchmarks) smoothed by a Gaussian gate of width $\mathrm{FWHM}_g$, radiative gain $(E_1/E_2)^2$ and low-pass attenuation cancel identically at}
\begin{equation}
\mathrm{FWHM}_g^* = \frac{2\hbar\sqrt{2\ln 2}}{\sqrt{E_1^2-E_2^2}}\sqrt{4\ln\!\left(\frac{E_1}{E_2}\right)},
\label{eq:thm4}
\end{equation}
\textit{yielding $392.89\;\mathrm{as}$ for para-fluoroaniline EOM-3 ($5.9045\;\mathrm{eV}$) vs.\ PBE-5 ($5.2600\;\mathrm{eV}$).}

\textbf{Theorem 5 (3D Euler orientation-cone moments).} \textit{For independent box-uniform Euler angles $(\alpha,\beta,\gamma)\in[-\theta,\theta]^3$ (distinct from a geodesic-cone Haar measure on $\mathrm{SO}(3)$) under $R=R_z(\alpha)R_y(\beta)R_x(\gamma)$, $\mathbb{E}[R]=\sinc^2(\theta/\pi)\,I_3$ ($1.0000, 0.9774, 0.9119, 0.6839$ at $\theta=0^\circ,15^\circ,30^\circ,60^\circ$).}

\textbf{Theorem 6 (Slepian band-limited kernel and prior-band criteria).} \textit{A white-spectrum process band-limited to $[E_{\min},E_{\max}]$ has exact covariance $K_{jl}(\mathbf{t})=\cos[\bar{\omega}(t_j-t_l)]\sinc[\Delta\omega_{\mathrm{half}}(t_j-t_l)/\pi]$, whose first zero at $K_t=2$ coincides with $\Delta t_2^*$.} We benchmark four continuous prior-band objectives ($\eta=10^{-4}$): pure Slepian D-optimality ($\mathcal{I}_{\mathrm{Slep}}$), Slepian A-optimal distortion ($\mathcal{A}_{\mathrm{Slep}}$~\cite{Mohammadi2014}), prior-band two-mode Fisher D-optimality ($\mathcal{F}_{\mathrm{pair}}$~\cite{Bolzonello2024}), and quadrature-augmented SQIC ($\SQIC$):
\begin{align}
\mathcal{I}_{\mathrm{Slep}}(\mathbf{t}) &= \frac{1}{2}\log\det\!\left(I_{K_t} + \frac{K(\mathbf{t})}{\eta}\right), \label{eq:slep}\\
\mathcal{A}_{\mathrm{Slep}}(\mathbf{t}) &= \frac{1}{K_t}\Tr\!\left[\left(I_{K_t} + \frac{K(\mathbf{t})}{\eta}\right)^{-1}\right], \label{eq:aopt}\\
\mathcal{F}_{\mathrm{pair}}(\mathbf{t}) &= \mathbb{E}_{E_a,E_b}\!\left[\frac{1}{2}\log\det\!\left(\eta I_4 + G_{ab}(\mathbf{t})\right)\right], \label{eq:fisher}\\
\SQIC(\mathbf{t}) &= \mathcal{I}_{\mathrm{Slep}}(\mathbf{t}) \nonumber\\
&\quad + \frac{1}{2}\log\!\left(1 - \max_{E\in[E_{\min},E_{\max}]}|A_{\mathbf{t}}(2\omega)|^2\right). \label{eq:sqic}
\end{align}
Whenever a half-cycle blind spot falls inside $[E_{\min},E_{\max}]$ (e.g., $\Delta t=0.25\;\mathrm{fs}$ at $E^*=8.271335\;\mathrm{eV}$), Eq.~\eqref{eq:sqic} diverges analytically to $-\infty$.

\section{Converged Quantum-Chemical Benchmarks and Unified Full-Space Multipole Scope}

All excited-state calculations use PySCF~2.15.1~\cite{Sun2020} with \texttt{def2-tzvpd}~\cite{Weigend2005,Rappoport2010}, pairing full TDDFT (PBE~\cite{Perdew1996}, $16$ singlet roots) with frozen-core CCSD, Lambda, and left/right EOM-EE-CCSD ($8$ singlet roots, residuals $<10^{-9}$, biorthogonality $<7\times 10^{-9}$; Supplemental Tables~S1--S2 and Table~S6):
\begin{enumerate}
\item \emph{Para-fluoroaniline} ($\mathrm{C}_6\mathrm{H}_6\mathrm{FN}$, $C_s$ aromatic with pyramidal $-\mathrm{NH}_2$ nitrogen $0.283\;\text{\AA}$ out of the $\mathrm{C\text{-}H\text{-}H}$ plane, $353$ AOs, $8$ frozen core, $T_1=0.01149$): EOM-8 span $4.566\text{--}7.016\;\mathrm{eV}$ vs.\ PBE-16 $4.109\text{--}6.882\;\mathrm{eV}$; minimum 18-point source distance is $6.614\;\mathrm{bohr}$ to $^{19}\mathrm{F}$ ($16.369\;\mathrm{bohr}$ to $^{14}\mathrm{N}$). Its EFG components ($q_{xx-yy}, q_{zz}, q_{xy}, q_{xz}, q_{yz}$) are expressed in the fixed local frame $L_f$ (Table~S6) while $\bm{\mu}$ remains in the molecular lab frame.
\item \emph{Formamide} ($\mathrm{HCONH}_2$, planar $C_s$ amide, $141$ AOs, $3$ frozen core, $T_1=0.01638$): EOM-8 residuals $8.81\times 10^{-10}/7.76\times 10^{-10}$, biorthogonality $1.69\times 10^{-9}$, EOM-8 span $5.665\text{--}8.786\;\mathrm{eV}$ vs.\ PBE-16 $5.367\text{--}9.275\;\mathrm{eV}$; minimum source--atom distance $9.668\;\mathrm{bohr}$ ($13.858\;\mathrm{bohr}$ to $^{14}\mathrm{N}$).
\item \emph{\textit{gauche}-Fluoroaminomethane} ($\mathrm{CH}_2\mathrm{F\text{-}NH}_2$, non-planar $C_1$ saturated amine, $150$ AOs, $3$ frozen core, $T_1=0.01088$): EOM-8 residuals $8.22\times 10^{-10}/6.94\times 10^{-10}$, biorthogonality $4.91\times 10^{-10}$, EOM-8 span $6.522\text{--}10.074\;\mathrm{eV}$ vs.\ PBE-16 $5.494\text{--}9.593\;\mathrm{eV}$; minimum source--atom distance $9.729\;\mathrm{bohr}$ ($13.992\;\mathrm{bohr}$ to $^{14}\mathrm{N}$).
\end{enumerate}

All \texttt{libcint} one-electron AO operators match frozen reference arrays to $10^{-14}\text{--}10^{-12}$. Because para-fluoroaniline fails one-to-one PBE$\{3,5\}$--EOM$\{3,4\}$ state matching ($|O_{33}|=0.7141/0.7149$, $|O_{54}|=0.7365/0.7334 < 0.80$; exit code 43 retained) due to a $\sim 40.5^\circ$ mixing angle in the selected basis inside a $91.03\%$-captured 2D subspace (true subspace principal cosines $0.9707$ and $0.9372$, corresponding to principal angles $13.90^\circ$ and $20.41^\circ$~\cite{Davis1970}) alongside a $+813.3\;\mathrm{meV}$ blue shift and $+68.1\%$ splitting expansion (Fig.~S1), we adopt a state-label-free measurement design that avoids one-to-one excited-state indexing.

Finally, to evaluate the N-centered $l=0\text{--}12$ regular solid-harmonic expansion of $\hat{V}_{\mathrm{src}}$ on an identical mathematical footing across all three molecules, we compute \emph{unified full-space analytical Gaussian moments} on the \texttt{def2-tzvpd} bases (reproducing the exact $l=0$ constant potential $v_0 S$ to $<10^{-12}\%$ Frobenius error on all three molecules, thereby avoiding the $0.208\%/0.040\%$ $S^{-1}$-metric $l=0$ truncation error of clipped-sphere $r<0.98 R_{\min}$ numerical grids; Fig.~S2). Under the basis-invariant full-AO $S^{-1}$-metric norm, para-fluoroaniline reaches a minimum at $l=9$ ($26.22\%$) before rising to an $l=12$ truncation residual of \textbf{$34.22\%$} ($36.70\%$ trace-free, reflecting diffuse-AO overlap with the $6.614\;\mathrm{bohr}$ source--$^{19}\mathrm{F}$ proximity), whereas formamide and \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ decay monotonically to \textbf{$1.15\%$} ($1.79\%$ trace-free) and \textbf{$0.191\%$} ($0.313\%$ trace-free). Quantifying low-energy equivalence via the strictly biorthogonal-invariant physical future-force response-weight residual $\|\Delta W_{F_N}^{(l)}\|_F/\|W_{F_N}\|_F$ [Eq.~\eqref{eq:biorth_weight}; rescaling invariance $<10^{-11}\%$ under both adversarial $c_6=10, c_{n\neq 6}=0.1$ and random rescaling], $l=12$ EOM-8 force-coupling residuals drop to \textbf{$0.316\%$} (PFA), \textbf{$0.0145\%$} (formamide), and \textbf{$0.0036\%$} (\textit{gauche}), with corresponding dipole/EFG coupling residuals of $0.538\%/0.329\%$, $0.0223\%/0.0173\%$, and $0.0031\%/0.0037\%$ (PBE-16 $W_{F_N}$: $0.266\%, 0.0254\%, 0.0115\%$). External potentials that differ strongly across the full AO space can therefore yield closely matched low-energy force-coupling weights (note that these weight residuals quantify operator-coupling equivalence rather than providing a direct bound on posterior force-prediction RMSE).

\section{Results}

\subsection{Centerpiece Mechanism: Three-Way Variance Decomposition, Same-Rank Denoising, and 14-Timestamp Equal-Budget Limits}

\begin{figure*}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/Fig1_Centerpiece_ThreeWay_14Time_Boundaries.pdf}
\caption{Centerpiece physical mechanism: exact three-way total-force variance decomposition, integer $16$-shot allocations vs.\ unified $14$-timestamp ($42$-slot) pure-dipole convex lower bounds, bilateral multi-grid short-pulse comparisons, and biorthogonal-invariant complementarity. (a)~Exact three-way split of four-time three-axis dipole residual variance ($K_t=4$, $12$ scalar readouts; active force modes in parentheses; EOM-8 left axis, PBE-16 right axis) normalized to \emph{total future-force variance} [Eq.~\eqref{eq:threeway_var}]: budget-intrinsic $\mathrm{EY}_{12}$ tail (red), dipole-direction misalignment (amber), and finite $1\%$ detector noise (blue), highlighting formamide EOM-8's \emph{same-rank denoising} contrast (adding $q_{zz}$ keeps rank $12$ and $0.42\%$ noiseless RMSE while cutting noisy error $9.77\%\to 2.98\%$). (b)~Integer $B=16$ comparisons on \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8 (long $60\;\mathrm{fs}$, deterministic timestamps; zero fractional exposures; rank, noiseless RMSE, and $1\%$ noisy RMSE evaluated on the \emph{same} integer shot vector): $16$ slots across $8$ three-axis timestamps reach $6.39\%$ ($0\%$ noiseless), yet the unified $14$-timestamp $42$-slot pure-dipole convex lower bound ($6.07\%$, crimson dash-dot) remains strictly above four-time local $q_{xy}$ hybrid ($4.59\%$, $\ge 1.32\times$); yellow diamonds show unknown $\pm 1\;\mathrm{as}$ shared clock jitter ($3.11\%$ zero detector noise / $4.98\%$ at $1\%$ noise). (c)~Short $1.5\;\mathrm{fs}$ Volterra ($\tau_G=3\;\mathrm{fs}$, $B=16$) bilateral multi-grid comparison ($4\mathrm{t}, 6\mathrm{t}, 8\mathrm{t}, 14\mathrm{t}$): on \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$, six-time dipole ($2.92\%$) overtakes four-time certified-B\&B hybrid ($2.93\%$), whereas matched multi-grid hybrid wins on $6\mathrm{t}$ ($2.80\%$ vs.\ $2.90\%$ LB) and beats the $14$-time $42$-slot dipole LB ($2.77\%$) at $8\mathrm{t}$ ($2.70\%$) and $14\mathrm{t}$ ($2.65\%$; PFA $4.00\%$ LB $\to 1.39\%$, formamide $3.78\%$ int.\ [$3.77\%$ LB] $\to 2.68\%$). (d)~Own-state dark-residual removal ($97.8\%$ PFA EOM-4, $95.9\%$ formamide EOM-2; off-diagonal cross-terms $+2.1\%, +4.0\%$) and biorthogonal-invariant $200$-direction $S^2$ weak-field pure-E1 polarization map ($91.0\%, 80.5\%, 97.5\%$; formamide $\hat{x},\hat{y}$ favor strongest $q_{zz}$).}
\label{fig:centerpiece}
\end{figure*}

To determine \emph{whether} extra readouts supply missing independent dimensions or denoise already-observable directions, and \emph{how} timing freedom shifts local EFG's edge, Fig.~\ref{fig:centerpiece} applies Eqs.~\eqref{eq:mmse_null}--\eqref{eq:threeway_var} alongside non-negative integer allocations and unified $14$-timestamp dipole convex lower bounds across long-drive and short-pulse models:

\begin{enumerate}
\item \emph{Three-way total-force variance split, formamide same-rank denoising, and truncation dependence [Fig.~\ref{fig:centerpiece}(a)]:} With $4$ deterministic timestamps and $3$ dipole axes ($12$ scalar readouts), Eq.~\eqref{eq:threeway_var} partitions residual future-force variance across all six datasets. In $C_s$ para-fluoroaniline EOM-8 ($12$ active real force modes at $10^{-12}$, $\mathrm{RMSE}_{\mathrm{EY}}(12)\approx 0$, unclipped $3.6\times 10^{-5}\%$), total residual variance ($1.208\%$; $10.993\%$ RMSE) splits into $0.000\%$ $\mathrm{EY}_{12}$ + $0.017\%$ misalignment + $1.191\%$ detector noise ($98.59\%$ of residual variance from noise; $1.305\%$ noiseless RMSE). Formamide EOM-8 provides a clean \emph{same-rank denoising} contrast: although it has $16$ formally active real modes, its four tail eigenvalues carry only $0.00015\%$ of total force variance ($\mathrm{RMSE}_{\mathrm{EY}}(12)=\mathbf{0.122\%}$), so total residual variance ($0.9536\%$; $9.765\%$ RMSE) splits into $0.00015\%$ $\mathrm{EY}_{12}$ + $0.0016\%$ misalignment ($0.00158\%$, combining to $0.00173\%$ noiseless variance / $0.4160\%$ noiseless RMSE) + $0.9518\%$ detector noise ($99.82\%$ of residual variance). Adding four local $q_{zz}$ readouts ($12\to 16$ shots, distinct from the equal-$B=16$ comparison below where $14$-time pure-dipole $\mathrm{LB}_{14t}=6.895\%$ vs.\ $2.976\%$ hybrid gives $\ge 2.31\times$) leaves the observable rank unchanged at \textbf{$12$} and deterministic zero-noise RMSE identical at \textbf{$0.4160\%$}, yet cuts $1\%$ noisy error by $3.28\times$ from \textbf{$9.765\%$} to \textbf{$2.976\%$}. Crucially, truncating formamide PBE at $8$, $12$, and $16$ roots shifts four-time dipole zero-noise RMSE across $0.779\%$, $43.564\%$, and $45.041\%$ ($f_{\mathrm{null}}=\mathbf{15.35\%}$, \textbf{$98.18\%$}, and \textbf{$98.60\%$}), confirming that noise- vs.\ null-space dominance depends on retained state count rather than representing a fixed intrinsic molecular category. By sharp contrast, in $C_1$ \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8 (also $16$ active modes), total residual variance ($3.010\%$; $17.350\%$ RMSE, $1.78\times$ formamide's actual noisy error) splits into \textbf{$1.277\%$} budget-intrinsic $\mathrm{EY}_{12}$ tail + \textbf{$1.682\%$} dipole-direction misalignment + only \textbf{$0.051\%$} detector noise, imposing $\mathrm{RMSE}_{\min}(r\le 12)\ge\mathbf{11.301\%}$ ($92\times$ above formamide EOM-8's ideal $12$-readout RMSE bound) and locking deterministic zero-noise four-time dipole error at \textbf{$17.201\%$} ($f_{\mathrm{null}}=\mathbf{98.29\%}$ of residual variance; $2.959\%$ of total force variance). Dense $16$-root PBE spectra show the same three-way structure: PFA PBE-16 ($6.223\% = 0.002\% + 1.393\% + 4.828\%$, $\mathrm{EY}_{12}=0.497\%$ RMSE), formamide PBE-16 ($20.575\% = 0.934\% + 19.353\% + 0.288\%$, $\mathrm{EY}_{12}=9.664\%$), and \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ PBE-16 ($16.537\% = 2.767\% + 13.588\% + 0.182\%$, $\mathrm{EY}_{12}=16.634\%$, $\mathrm{EY}_{16}=11.484\%$).

\item \emph{Integer $16$-shot allocations, $14$-timestamp pure-dipole bounds, clock jitter, and bilateral short-pulse multi-grid limits [Fig.~\ref{fig:centerpiece}(b,c)]:} Across the 4/5/6/7/8-root EOM truncation ladder on \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$, $f_{\mathrm{null}}$ evolves as $0.00\% / 0.00\% / 0.00\% / \mathbf{69.35\%} / \mathbf{98.29\%}$ (7 roots: $5.29\%$ noiseless, $\mathrm{EY}_{12}=3.225\%$; PBE 4/6/8/12/16: $0.0\%/0.0\%/76.2\%/97.8\%/98.9\%$). Evaluating strictly integer $B=16$ shot vectors on \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8 (zero fractional exposures; rank, noiseless RMSE, and $1\%$ noisy RMSE computed on the \emph{exact same} integer vector; Table~S6) clarifies equal-budget conditioning: (i)~six-time $16$-slot full-rank dipole (\texttt{111 111 011 011 111 111}) reaches rank $16$, $0\%$ deterministic noiseless RMSE, and $7.650\%$ noisy error; (ii)~six-time repeated-slot dipole (\texttt{111 111 020 020 111 111}) lowers noisy error slightly to $7.599\%$ only by dropping to rank $14$ ($4.741\%$ noiseless); and (iii)~eight-time three-axis $16$-slot dipole (\texttt{011 111 100 011 011 100 111 011}) attains rank $16$, $0\%$ noiseless error, and \textbf{$6.391\%$} noisy error (vs.\ $2\times 8$ dual-axis \texttt{viewY} at $42.68\%$). Nevertheless, opening the entire \emph{unified $14$-timestamp $42$-slot three-axis dipole pool} ($\mathbf{t}_{14}=\mathbf{t}_4\cup\mathbf{t}_6\cup\mathbf{t}_8$) imposes a continuous convex lower bound of \textbf{$6.067\%$} (verified to $<10^{-3}$ pp), strictly above four-time local $q_{xy}$ hybrid (\textbf{$4.585\%$}, rank $16$, $\ge\mathbf{1.32\times}$; likewise $8.628\%$ vs.\ $2.836\%$ [$\ge 3.04\times$] on PFA EOM-8 and $6.895\%$ vs.\ $2.976\%$ [$\ge 2.31\times$, exact $2.317\times$] on formamide EOM-8). Zero-noise full-rank recovery assumes known timestamps (deterministic or read back): introducing unknown shared per-timestamp uniform $\pm 1\;\mathrm{as}$ clock jitter elevates optimal \emph{linear} LMMSE risk on \textit{gauche} $4\times 4$ hybrid from $0\%$ to \textbf{$3.108\%$} (zero detector noise) and from $4.585\%$ to \textbf{$4.979\%$} ($1\%$ detector noise; PFA $0.883\% / 3.131\%$; formamide $1.106\% / 3.393\%$; \textit{gauche} $8\mathrm{t}$ \texttt{viewY} $41.15\% / 43.97\%$). For a full-rank prepared state over $2.2\text{--}5.0\;\mathrm{fs}$, post-turn-off dephasing down to $\tau_G=3\;\mathrm{fs}$ and $\tau_E=5\;\mathrm{fs}$ preserves $f_{\mathrm{null}}=\mathbf{96.1\%\text{--}97.8\%}$ in \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$.

Under ultrafast $1.5\;\mathrm{fs}$ Volterra preparation ($\tau_G=3\;\mathrm{fs}$, $K_{\mathrm{eff}}=27$; Fig.~\ref{fig:centerpiece}(c), verified identically across $256$- and $310$-node quadrature), bilateral multi-grid comparisons show how sampling-time freedom and local channels interact: on \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ ($12$-shot dipole zero-noise error $0.0217\%$, $f_{\mathrm{null}}=0.0034\%$), certified convex branch-and-bound on the $4$-time grid ($\mathrm{gap}\le 0.0008$ pp across all six $4$-time problems) confirms $3.093\%$ optimal dipole (B\&B $\mathrm{LB}=3.092\%$, continuous $\mathrm{LB}=3.064\%$) vs.\ $3.223\%$ uniform hybrid and $2.930\%$ optimal hybrid (B\&B $\mathrm{LB}=2.929\%$). Giving pure dipole sensing $6$ timestamps already yields a feasible integer schedule at \textbf{$2.924\%$} (continuous $\mathrm{LB}=2.897\%$), beating four-time certified hybrid ($2.930\%$). Yet granting both modalities equal multi-grid timing freedom restores local hybrid's lead at every matched grid: $2.799\%$ vs.\ $2.924\%$ ($\mathrm{LB}=2.897\%$) on $6\mathrm{t}$, $2.700\%$ vs.\ $2.884\%$ archived integer dipole (nearby feasible vector $2.882\%$; Table~S6) on $8\mathrm{t}$, and $2.652\%$ on $14\mathrm{t}$---both $8\mathrm{t}$ and $14\mathrm{t}$ hybrid beating the unified $14$-timestamp $42$-slot pure-dipole continuous lower bound of \textbf{$2.768\%$} ($\ge 1.02\times$ [$1.025\times$] and $\ge 1.04\times$ [$1.044\times$]; vs.\ $3.999\%$ LB vs.\ $1.395\%$ [$\ge 2.86\times$] on PFA and $3.769\%$ LB [$3.776\%$ int.] vs.\ $2.678\%$ [$\ge 1.40\times$] on formamide). Because long- and short-pulse scenarios differ simultaneously in pulse duration, gating, dephasing kernel, noise calibration, and forecast horizon, this compressed margin reflects the joint short-window regime rather than pulse duration alone.

\item \emph{Own-state dark residual removal and biorthogonal-invariant $S^2$ complementarity [Fig.~\ref{fig:centerpiece}(d)]:} Consistent with dipole-weighted spectral filtering of electronic density dynamics~\cite{Dubey2026}, exact quadratic decomposition on $[12,30]\;\mathrm{fs}$ in the SNR-limited $C_s$ molecules confirms that finite-window off-diagonal inter-state cross-terms account for $+2.14\%$ (PFA EOM-8) and $+3.99\%$ (formamide EOM-8) of total residual variance; within the dominant mode-diagonal sum, near-dark root~4 (EOM-4) of $8$-root PFA ($75.19\%$ diagonal share) and root~2 (EOM-2) of $8$-root formamide ($90.71\%$) carry the bulk of dipole-missed force, and normalizing by each dark state's \emph{own} residual shows that local $q_{zz}$ removes \textbf{$97.76\%$} ($8$-root PFA root~4) and \textbf{$95.88\%$} ($8$-root formamide root~2). Because strong EFG channels sharing bright-state weights with $\bm{\mu}$ are redundant, weaker EFG channels frequently outperform the strongest channel in joint sensing (PFA multipolar: complementary $q_{zz}$ $2.84\%$ vs.\ strongest $q_{xz}$ $4.64\%$; \textit{gauche}: all four weaker EFGs beat strongest $q_{zz}$ $5.82\%$, with worst-solo $q_{xy}$ [$86.47\%$] reaching $4.59\%$). Scanning $200$ $S^2$ pure-E1 polarizations at strictly biorthogonal-invariant weak-field excitation norm $\|\mathbf{c}^{(1)}\|_{\mathrm{biorth}}=[\sigma_y\sum_n |v_{0n}v_{n0}|\|\mathbf{B}_n\|_2^2]^{1/2}=0.01\ll 1$ (invariant under random $c_n\in[0.1,10]$ to $<5\times 10^{-9}$) and comparing the best of the four weaker EFG channels against the strongest EFG per polarization direction (with per-direction noise scaling) confirms weak-EFG superiority over $91.0\%$ (PFA, $\hat{x},\hat{y},\hat{z},\mathrm{diag}$ True), $80.5\%$ (formamide, where $\hat{x}$ [$q_{zz}$ $3.31\%$ vs.\ $q_{xx-yy}$ $4.53\%$] and $\hat{y}$ [$2.31\%$] favor strongest $q_{zz}$), and $97.5\%$ (\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$)---a prevalent, polarization-dependent per-direction complementarity effect rather than a fixed-channel universal law.
\end{enumerate}

\subsection{Local Gains Under Known Excitation Drives and Exact AO-Invariant Multipolar Perturbations}

\begin{figure*}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/Fig2_KnownDrive_ExactAO_14Time.pdf}
\caption{Local $^{14}\mathrm{N}$ EFG gains beyond known drives and integer $16$-shot pure-dipole baselines across both individual fixed grids ($4\mathrm{t}$, $3\times 6$, $2\times 8$) and their unified $14$-timestamp $42$-slot three-axis pool (fixed full-signal absolute noise, $B=16$, $n_i\in\mathbb{Z}_{\ge 0}$, $\sum n_i=16$). (a)~Regime~A: known temporal drive with uncertainty $\alpha\in[2\%,100\%]$ comparing best $3$-grid integer dipole allocations (dashed), $3$-grid continuous convex lower bounds (colored dotted), unified $14$-time $42$-slot dipole lower bounds at $\alpha=10\%,20\%$ (open diamonds), and best local EFG protocols (solid). (b)~Exact $\Tr(S^{-1}\hat{A}S^{-1}\hat{B})$ AO- and biorthogonal-invariant Regime~B [Eq.~\eqref{eq:regimeB_exact}, AO-transform invariance $<10^{-10}$, biorthogonal invariance $<2\times 10^{-9}$ pp, prior $f_{\mathrm{mult}}=25\%$, drive-only $50.03\%$]: even against the unified $14$-time $42$-slot continuous convex dipole lower bound (dark red dash-dot: $4.73\%$, $8.40\%$, $11.49\%$), local EFG cuts error to $3.26\%$ (PFA, $\ge 1.45\times$), $3.32\%$ (formamide, $\ge 2.52\times$), and $7.53\%$ (\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$, $\ge 1.52\times$; stars: deterministic 10k MC on $3$-grid dipole winners and local protocols, $|z|\le 1.62$).}
\label{fig:knowndrive}
\end{figure*}

\begin{table*}[t]
\caption{Same-condition comparison of known-drive-only, feasible non-negative integer $16$-shot pure-dipole allocations on $4\mathrm{t}$ and $3\times 6$ grids alongside the unified $14$-timestamp $42$-slot three-axis dipole continuous convex lower bound $\mathrm{LB}_{14t}$ in brackets (zero fractional-shot approximations), and local $^{14}\mathrm{N}$ EFG protocols across all three EOM-8 molecules (fixed full-signal per-class noise, $B=16$, deterministic timestamps, future $12\text{--}30\;\mathrm{fs}$ $^{14}\mathrm{N}$ force RMSE in \%). Regime~B uses the exact AO- and biorthogonal-invariant inner product $\Tr(S^{-1}\hat{A}S^{-1}\hat{B})$ with prior $f_{\mathrm{mult}}$. Note that \texttt{hyb\_opt} uses each molecule's fixed complementary EFG channel ($q_{zz}$ on PFA/formamide, $q_{xy}$ on \textit{gauche}) rather than re-optimizing per row. Last column gives conservative downward-truncated error reductions over $\mathrm{LB}_{3g}$ (and over $\mathrm{LB}_{14t}$ in parentheses) alongside additive $1\%$-resolution future-force CMI $I_{1\%}^{\mathrm{hyb}}$ [Eq.~\eqref{eq:cmi_1pct}] for adding $4$ local EFG readouts onto the $12$-readout $3\times 4$ dipole baseline ($^\dagger$on PFA, $I_{1\%}^{\mathrm{hyb}}$ evaluates \texttt{hyb\_opt} rather than the EFG-4 RMSE winner). All $12/12$ $3$-grid dipole winners and $12/12$ local winners are verified by direct MC (Table~S3, $|z|\le 2.104$), while $\mathrm{LB}_{14t}$ is verified analytically and by independent cutting-plane optimization. Reported gain ratios are rounded conservatively downward from unrounded values.}
\label{tab:knowndrive}
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llccccccc@{}}
\toprule
Regime & Molecule (EOM-8) & Drive only & \texttt{Dip16} (4t) & \texttt{Dip16} (6t) $[\mathrm{LB}_{14t}]$ & \texttt{hyb\_max} & \texttt{hyb\_opt} & EFG-4 & Gain vs $\mathrm{LB}_{3g}$ ($\mathrm{LB}_{14t}$) / $I_{1\%}^{\mathrm{hyb}}$ \\
\midrule
\multirow{3}{*}{Regime~A ($\alpha=10\%$)} & $p$-Fluoroaniline & 10.00 & 2.35 & 2.36 [2.35] & 1.79 & 1.99 & \textbf{1.67} & $\ge 1.40\times$ ($\ge 1.40\times$) / $1.22\;\mathrm{b}^\dagger$ \\
 & Formamide & 10.00 & 3.80 & 3.79 [3.78] & \textbf{2.24} & \textbf{2.24} & 3.30 & $\ge 1.69\times$ ($\ge 1.68\times$) / $1.84\;\mathrm{b}$ \\
 & \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ & 10.00 & 2.52 & 2.46 [2.40] & 2.27 & \textbf{2.14} & 4.34 & $\ge 1.12\times$ ($\ge 1.11\times$) / $1.07\;\mathrm{b}$ \\
\midrule
\multirow{3}{*}{Regime~A ($\alpha=20\%$)} & $p$-Fluoroaniline & 20.00 & 3.99 & 4.00 [3.98] & 2.41 & 2.23 & \textbf{2.11} & $\ge 1.87\times$ ($\ge 1.87\times$) / $2.57\;\mathrm{b}^\dagger$ \\
 & Formamide & 20.00 & 5.50 & 5.48 [5.46] & \textbf{2.59} & \textbf{2.59} & 4.43 & $\ge 2.11\times$ ($\ge 2.11\times$) / $3.04\;\mathrm{b}$ \\
 & \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ & 20.00 & 3.96 & 3.48 [3.31] & 2.97 & \textbf{2.59} & 7.50 & $\ge 1.33\times$ ($\ge 1.27\times$) / $2.17\;\mathrm{b}$ \\
\midrule
\multirow{3}{*}{Exact Reg.~B ($f_{\mathrm{mult}}=25\%$)} & $p$-Fluoroaniline & 50.03 & 4.73 & 4.74 [4.73] & 4.06 & 4.29 & \textbf{3.26} & $\ge 1.45\times$ ($\ge 1.45\times$) / $2.41\;\mathrm{b}^\dagger$ \\
 & Formamide & 50.03 & 8.58 & 8.52 [8.40] & \textbf{3.32} & \textbf{3.32} & 6.03 & $\ge 2.53\times$ ($\ge 2.52\times$) / $4.56\;\mathrm{b}$ \\
 & \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ & 50.03 & 16.53 & 13.00 [11.49] & 9.00 & \textbf{7.53} & 15.73 & $\ge 1.67\times$ ($\ge 1.52\times$) / $6.93\;\mathrm{b}$ \\
\midrule
\multirow{3}{*}{Exact Reg.~B ($f_{\mathrm{mult}}=50\%$)} & $p$-Fluoroaniline & 70.72 & 6.41 & 6.43 [6.41] & 5.21 & 5.17 & \textbf{4.01} & $\ge 1.59\times$ ($\ge 1.59\times$) / $3.21\;\mathrm{b}^\dagger$ \\
 & Formamide & 70.72 & 8.28 & 8.21 [8.09] & \textbf{3.21} & \textbf{3.21} & 5.98 & $\ge 2.52\times$ ($\ge 2.52\times$) / $4.54\;\mathrm{b}$ \\
 & \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ & 70.72 & 23.18 & 16.39 [13.33] & 10.82 & \textbf{8.22} & 20.74 & $\ge 1.90\times$ ($\ge 1.62\times$) / $8.63\;\mathrm{b}$ \\
\bottomrule
\end{tabular}}
\end{table*}

Even when the nominal excitation waveform is largely known, Table~\ref{tab:knowndrive} and Fig.~\ref{fig:knowndrive} test whether local $^{14}\mathrm{N}$ EFG readouts add irreplaceable precision beyond pure-dipole measurements under Eqs.~\eqref{eq:regimeA_exact}--\eqref{eq:regimeB_exact}. Opening the unified $14$-timestamp $42$-slot three-axis dipole pool lowers \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$'s pure-dipole bound noticeably in Regime~B (from $\mathrm{LB}_{3g}=12.64\%/15.67\%$ to $\mathrm{LB}_{14t}=11.49\%/13.33\%$; on Regime~A $\alpha=10\%$, six-time integer dipole reaches $2.46\%$ [interior-dropped vector $2.484\%$] and $\mathrm{LB}_{14t}=2.40\%$). Against this $42$-slot pure-dipole convex lower bound, feasible protocols incorporating local EFG (pure EFG-4 on PFA; complementary hybrid on formamide and \textit{gauche}) still win across all $12/12$ conditions by conservatively \textbf{$\ge 1.11\text{--}2.11\times$} in Regime~A ($\ge 1.12\text{--}2.11\times$ vs.\ $\mathrm{LB}_{3g}$) and \textbf{$\ge 1.45\text{--}2.52\times$} in exact Regime~B ($\ge 1.45\text{--}2.53\times$ vs.\ $\mathrm{LB}_{3g}$), while the last column reports separately the additive $4$-readout $1\%$-resolution CMI for appending local EFG onto the $12$-readout $3\times 4$ dipole baseline. All $12/12$ three-grid dipole winners and all $12/12$ local winners pass deterministic direct MC verification (Table~S3, $|z|\le 2.104$), while the $14$-time pool bounds are confirmed both by KKT duality and independent cutting-plane optimization (agreement $<3.3\times 10^{-4}$ pp; note that on PFA Regime~A $\alpha=10\%$, fixed-channel \texttt{hyb\_opt} [$q_{zz}$, $1.99\%$] exceeds \texttt{hyb\_max} [$q_{xz}$, $1.79\%$] because \texttt{hyb\_opt} is not re-optimized per row, whereas EFG-4 wins at $1.67\%$).

Table~\ref{tab:knowndrive} also supplies strictly valid instances of the Attia \emph{et al.}~\cite{Attia2018} divergence between D-optimal (log-determinant) and A-optimal (trace/RMSE) objectives: in exact Regime~B ($f_{\mathrm{mult}}=25\%$) on para-fluoroaniline, adding $q_{zz}$ yields higher $1\%$-resolution CMI than $q_{xz}$ ($2.407$ vs.\ $2.060\;\mathrm{bits}$) yet slightly larger force RMSE ($4.285\%$ vs.\ $4.058\%$); on \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$, $q_{xx-yy}$ ($6.797\;\mathrm{b}$, $9.390\%$) and $q_{yz}$ ($6.171\;\mathrm{b}$, $11.521\%$) likewise carry higher CMI than $q_{zz}$ ($6.044\;\mathrm{b}$, $9.003\%$) while incurring larger RMSE; and in Regime~A ($\alpha=10\%$) on para-fluoroaniline, integer $16$-shot dipole $[4,0,0]\times 4$ achieves higher latent-drive MI ($14.889\;\mathrm{b}$) than $4\times 4$ EFG-4 ($14.407\;\mathrm{b}$) yet $1.41\times$ larger future-force error ($2.35\%$ vs.\ $1.67\%$). (By contrast, on formamide Regime~A $\alpha=20\%$, integer $16$-shot dipole $[2,2,0]\times 4$ attains $21.837\;\mathrm{b}$ with continuous MI upper bound $21.842\;\mathrm{b}$, strictly below $4\times 4$ hybrid at $23.233\;\mathrm{b}$.)

\subsection{Prior-Band Timing Optimization Under Strictly Deterministic Timestamps}

\begin{figure*}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/Fig3_Deterministic_Timing_Comparison.pdf}
\caption{Prior-band timing comparison under strictly deterministic timestamps ($K_t=4$, $[1.25,2.00]\;\mathrm{fs}$, $[4.5,9.5]\;\mathrm{eV}$, $1\%$ relative noise, zero timing jitter). (a)~Unified $196$-dimensional basis across all three EOM-8 molecules: pure Slepian MI, Bolzonello pair Fisher, and full SQIC converge within $\sim 12\;\mathrm{as}$ to the same end-anchored paired layout ($[2.000,1.86\text{--}1.87,1.38\text{--}1.39,1.250]\;\mathrm{fs}$), beating uniform span ($0.25\;\mathrm{fs}$), band-SQIC-optimized uniform spacing ($0.169\;\mathrm{fs}$), and all $1{,}000$ random schedules (dashed ticks) on all three EOM-8 molecules. (b)~Validation on $400$ random held-out multi-mode synthetic spectra ($[4.5,9.5]\;\mathrm{eV}$): across the four paired criteria, error drops by $2.16\text{--}2.29\times$ (3-mode p95; best $2.29\times$) and $1.82\text{--}1.87\times$ (8-mode median; best $1.87\times$) over band-optimized uniform.}
\label{fig:timing}
\end{figure*}

\begin{table*}[t]
\caption{Head-to-head evaluation of independently optimized $K_t=4$ prior-band sampling criteria across all six converged \texttt{def2-tzvpd} datasets under strictly deterministic timestamps (unified $196$-dim $60\;\mathrm{fs}$ basis, $4$-channel hybrid $[\mu_x,\mu_y,\mu_z,\mathrm{EFG}_{\max}]$, $1\%$ per-slot relative noise, zero timing jitter, future $12\text{--}30\;\mathrm{fs}$ $^{14}\mathrm{N}$ force RMSE in \%; search constraints $t_1=2.000\;\mathrm{fs}$ fixed and $\Delta t\ge 50\;\mathrm{as}$), alongside $1{,}000$ random schedules and Spearman rank correlations $\rho$ between negative criterion score and RMSE across $N=200$ qualifying schedules drawn from the $1{,}000$ candidates for both spectral bands. Note that ``Band-opt.\ unif.'' ($\Delta t=0.169\;\mathrm{fs}$) is selected by the $[4.5,9.5]\;\mathrm{eV}$ band SQIC criterion (not tuned per molecule). Adding unknown $\pm 1\;\mathrm{as}$ centered LMMSE timing jitter raises Full SQIC EOM-8 errors from $2.95\%/2.51\%/5.71\%$ to $3.03\%/2.93\%/6.30\%$ (confirmed by numerical quadrature).}
\label{tab:baselines}
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llcccccccccc@{}}
\toprule
\multirow{2}{*}{Molecule} & \multirow{2}{*}{Method} & \multicolumn{2}{c}{Random 1,000 (\%)} & Unif.\ span & Band-opt.\ unif. & Pure Quad & Pure Slep. & Bolz.\ Fish. & Full SQIC & \multicolumn{2}{c}{Spearman $\rho$ ($N{=}200$): Slep / SQIC} \\
 & & med (p05) & min1k & ($\Delta t{=}0.25$) & ($\Delta t{=}0.169$) & ($[4.5,9.5]$) & ($[4.5,9.5]$) & ($[4.5,9.5]$) & ($[4.5,9.5]$) & $[4.0,7.5]\;\mathrm{eV}$ & $[4.5,9.5]\;\mathrm{eV}$ \\
\midrule
\multirow{2}{*}{$p$-Fluoroaniline} & EOM-8 & 5.37 (3.71) & 3.14 & 4.84 & 4.19 & 6.16 & \textbf{2.93} & 2.94 & 2.95 & $+0.968$/$+0.933$ & $+0.801$/$+0.710$ \\
 & PBE-16 & 11.10 (7.57) & 6.65 & 9.11 & 7.94 & 17.97 & \textbf{6.31} & 6.34 & 6.35 & $+0.955$/$+0.926$ & $+0.671$/$+0.589$ \\
\midrule
\multirow{2}{*}{Formamide} & EOM-8 & 5.11 (3.21) & 2.62 & 11.61 & 4.98 & 5.73 & 2.55 & 2.52 & \textbf{2.51} & $+0.335$/$+0.314$ & $+0.682$/$+0.657$ \\
 & PBE-16 & 14.75 (13.18) & 12.96 & 23.80 & 13.54 & 15.37 & \textbf{12.94} & 12.96 & 12.96 & $+0.447$/$+0.444$ & $+0.765$/$+0.730$ \\
\midrule
\multirow{2}{*}{\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$} & EOM-8 & 10.45 (7.42) & 6.20 & 24.89 & 14.94 & 10.65 & 5.92 & 5.76 & \textbf{5.71} & $+0.296$/$+0.233$ & $+0.265$/$+0.270$ \\
 & PBE-16 & 25.91 (23.36) & 22.57 & 43.58 & 27.75 & 24.66 & 23.58 & 23.32 & \textbf{23.22} & $+0.067$/$+0.014$ & $+0.234$/$+0.236$ \\
\bottomrule
\end{tabular}}
\end{table*}

Holding the same strictly deterministic zero-jitter timestamp convention as Secs.~IV.A--B, independent multi-start continuous optimization over $[1.25,2.00]\;\mathrm{fs}$ with $t_1=2.000\;\mathrm{fs}$ fixed and minimum spacing $\Delta t\ge 50\;\mathrm{as}$ ($K_t=4$, Table~\ref{tab:baselines}, Fig.~\ref{fig:timing}, complete $16$-row Table~S4) yields two empirical findings on the $[4.5,9.5]\;\mathrm{eV}$ band: (i)~pure Slepian MI, Slepian A-opt, Bolzonello pair Fisher, and full SQIC all cluster within $\sim 12\;\mathrm{as}$ around the same end-anchored paired layout ($[2.000,1.856\text{--}1.868,1.382\text{--}1.394,1.250]\;\mathrm{fs}$), with SQIC adding only $-0.86\%$ to $+3.56\%$ error reduction over pure Slepian MI (acting as a mild worst-case regularizer rather than a qualitatively distinct design); and (ii)~this paired geometry beats uniform span ($\Delta t=0.25\;\mathrm{fs}$) by $1.43\text{--}4.63\times$ with $\mathrm{EFG}_{\max}$ (up to $7.34\times$ with $\mathrm{EFG}_0$: $31.94\%\to 4.35\%$), beats band-SQIC-optimized uniform spacing ($\Delta t=0.169\;\mathrm{fs}$) by \textbf{$1.04\text{--}2.62\times$} across all six datasets ($1.42\text{--}2.62\times$ EOM-8), beats all $1{,}000$ random schedules on $5/6$ datasets for pure Slepian ($4/6$ for full SQIC; on formamide PBE-16, full SQIC $12.964\%$ trails the random minimum $12.959\%$ slightly while rounding to $12.96\%$), and beats band-optimized uniform by $2.16\text{--}2.29\times$ ($11.7\%\text{--}12.5\%$ vs.\ $26.9\%$) and $1.82\text{--}1.87\times$ ($7.2\%\text{--}7.3\%$ vs.\ $13.4\%$) on $400$ random held-out multi-mode spectra (augmented by $101$ deterministic single-mode scans). Reintroducing unknown $\pm 1\;\mathrm{as}$ centered LMMSE timing jitter elevates Full SQIC EOM-8 errors cleanly from $2.95\%/2.51\%/5.71\%$ to $3.03\%/2.93\%/6.30\%$ (all $12$ deterministic headline schedules pass 10k direct MC in Table~S3, $|z|\le 1.93$).

\subsection{Zero-Fractional Hardware Noise Floors, Dual-Floor Crossovers, and Continuous $S^2/\mathrm{SO}(3)$ Viewing Scans}

\begin{figure*}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/Fig4_ZeroFrac_HardwareNoise_S2.pdf}
\caption{Zero-fractional integer $B=16$ allocations, dual-floor sensitivity crossover, and multi-start continuous viewing scans (unified $196$-dim basis, deterministic timestamps, $12\text{--}30\;\mathrm{fs}$ $^{14}\mathrm{N}$ force). (a)~Strictly integer $B=16$ protocols varying modality, axes, and timestamps under proportional $1\%$ noise (dashed) vs.\ fixed per-sensor-class absolute floors (solid); hybrid $4\times 4$ here uses each molecule's strongest EFG channel (giving $4.64\%$ on PFA vs.\ $2.84\%$ with complementary $q_{zz}$ in Fig.~\ref{fig:centerpiece}), pure EFG-4 selects the four of five EFG components with largest average RMS across the $16$ reference timestamps in $[1.25,2.00]\;\mathrm{fs}$, and the six-time dipole point uses the fixed $16$-shot integer vector \texttt{111 111 011 011 111 111} across all three molecules ($16$ active slots of $18$, rank $16$ on PFA/\textit{gauche}, rank $14$ on formamide, zero fractional exposures). (b)~Formamide EOM-8 sensitivity crossover between fixed $4\times 4$ hybrid and $4\times 4$ EFG-4 vs.\ $\eta_{\mathrm{hw}}=(\sigma_q/q_{\max,\mathrm{RMS}})/(\sigma_\mu/\mu_{\max,\mathrm{RMS}})$ (referenced to formamide's signal maxima; smaller $\eta_{\mathrm{hw}}$ means lower relative EFG noise): formamide's dipole floor gives $\eta_{\mathrm{hw}}^*=0.397$ ($1.89\%$ vs.\ $2.42\%$ at $\eta=0.295$), while PFA's unified floor gives $\eta_{\mathrm{hw}}^*=0.374$ ($5.60\%$ vs.\ $6.81\%$). (c)~Multi-start continuous $\mathrm{SO}(3)/S^2$ viewing scans ($500$ Fibonacci seeds + top-$25$ Nelder--Mead): numerical dual-polarization minima on \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8 are $23.31\%$ ($\mathrm{SO}(3)$, rel.) and $27.08\%$ ($S^2$, fixed abs.).}
\label{fig:alloc_s2}
\end{figure*}

Under fixed per-sensor-class absolute noise floors (Fig.~\ref{fig:alloc_s2}(a)), Slepian temporal rank inside $0.75\;\mathrm{fs}$ saturates at $\effDoF\approx 6.1\text{--}6.2$ ($[4.0,7.5]\;\mathrm{eV}$; $7.1\text{--}7.3$ on $[4.5,9.5]\;\mathrm{eV}$), preserving the integer $B=16$ allocation profile across all three EOM-8 benchmarks using the fixed non-cherry-picked $16$-shot six-time dipole vector \texttt{111 111 011 011 111 111} (rel./abs.: PFA $3.98\%/10.11\%$, formamide $7.33\%/9.66\%$, \textit{gauche} $7.46\%/7.65\%$; note that Fig.~\ref{fig:alloc_s2}(a) uses each molecule's strongest EFG channel, giving PFA $4.64\%$ vs.\ $2.84\%$ with complementary $q_{zz}$ in Fig.~\ref{fig:centerpiece}, while on dense $16$-state \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ PBE-16 under the same unified fixed absolute noise, paired $8\times 2$ [$23.23\%$] and strongest-EFG $4\times 4$ hybrid [$23.27\%$] are nearly tied---$0.035$ pp apart, both beating pure EFG-4 at $31.75\%$). On formamide EOM-8 (Fig.~\ref{fig:alloc_s2}(b)), defining $\eta_{\mathrm{hw}}=(\sigma_q/q_{\max,\mathrm{RMS}})/(\sigma_\mu/\mu_{\max,\mathrm{RMS}})$ relative to formamide's signal maxima, the preference between fixed $4\times 4$ hybrid and pure EFG-4 flips cleanly between $\eta_{\mathrm{hw}}=1.00$ ($2.98\%$ hybrid vs.\ $6.05\%$ EFG-4) and cross-molecule PFA-anchored floors ($\eta_{\mathrm{hw}}=0.2945$: $5.60\%$ EFG-4 vs.\ $6.81\%$ hybrid), with critical ratio $\eta_{\mathrm{hw}}^*=0.3965$ at formamide's dipole floor and $\eta_{\mathrm{hw}}^*=0.3740$ at PFA's unified dipole floor. Multi-start continuous viewing scans (Fig.~\ref{fig:alloc_s2}(c)) yield numerical dual-polarization minima of $23.31\%$ ($\mathrm{SO}(3)$ rel.) and $27.08\%$ ($S^2$ abs., strictly $\mathrm{SO}(2)$-invariant to $2.8\times 10^{-10}$) on \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8 (vs.\ $7.46\%/7.65\%$ six-time $16$-slot three-axis dipole), reported strictly as converged numerical optima documenting 3D active-dipole rank rather than a proven global analytical bound or chirality law.

\subsection{Open-Channel Certified Integer-Shot Cost Budgets}

\begin{figure*}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/Fig5_OpenChannel_Integer_Cost.pdf}
\caption{Open-channel discrete integer-shot optimization ($C_{\mathrm{tot}}=32$, $\kappa = \text{EFG}/\text{dipole shot cost}$) on para-fluoroaniline EOM-8 using convex branch-and-bound certified within numerical solver tolerance ($\mathrm{gap}\le 0.0010$ RMSE percentage points open pool; $\le 0.00145$ pp restricted channels). Dashed horizontal lines denote the eight-time single-view molecular-dipole reference \texttt{viewY8} ($7.350\%$ abs., $2.617\%$ rel., distinct from the $\omega^2$-weighted radiative \texttt{viewY} in Fig.~\ref{fig:stress}), as well as from the optimal four-time pure-dipole allocation ($7.331\%$ abs., $2.556\%$ rel.). (a)~Fixed absolute floor opening all $8$ channels: true hybrid beats both pure EFG-4 and pure dipole across all $\kappa\in\{1,2,4,8,16\}$, achieving duality gap $<0.00005$ pp at $\kappa=8$ ($3.813\%$ vs.\ $6.046\%$ strongest-EFG \texttt{ch6}) and $\kappa=16$ ($6.544\%$ vs.\ $7.331\%$ four-time pure dipole). (b)~Proportional $1\%$ noise opening all $6$ physically active channels: the open pool assigns \emph{zero shots} to strongest $q_{xz}$ at every $\kappa$, reaching $1.379\%$ at $\kappa=4$ and $1.881\%$ at $\kappa=8$.}
\label{fig:cost}
\end{figure*}

When EFG shots carry relative cost $\kappa\ge 1$, exact convex MMSE allocation strictly improves upon equal-shot and Cauchy--Schwarz allocations across all $12$ continuous-budget ($C_{\mathrm{tot}}=16$) para-fluoroaniline EOM-8 benchmarks (theoretically guaranteeing performance no worse than any feasible baseline; separate from the discrete integer $C_{\mathrm{tot}}=32$ budgets in Fig.~\ref{fig:cost}). For discrete integer budgets ($C_{\mathrm{tot}}=32$), our convex branch-and-bound solver reduces the $196$-dimensional objective identically (error $<10^{-7}$), opens the full channel pool simultaneously (all $8$ channels under fixed absolute noise, where symmetry-suppressed $A''$ channels naturally receive zero shots; all $6$ physically active channels $>1\%$ of class max RMS under proportional noise), and tracks $L_{\mathrm{pruned}}$ across every tolerance-pruned and near-integer-terminated child node (tightening near-integer relaxations to $10^{-11}$ before pruning so no valid dual lower bound can be lost).

Figure~\ref{fig:cost} and Table~S5 certify every PFA open-pool point within numerical solver tolerance $\mathrm{gap}\le 0.0010$ RMSE percentage points (restricted channels $\le 0.00145$ pp): under fixed absolute noise, opening all $8$ channels makes \emph{true dipole--EFG hybrid allocations optimal across all five cost regimes $\kappa\in\{1,2,4,8,16\}$}, achieving $1.299\%$ ($\kappa=1$), $1.711\%$ ($\kappa=2$), $2.147\%$ ($\kappa=4$, beating $3.140\%$ pure EFG-4), \textbf{$3.813\%$} at $\kappa=8$ (gap $<0.00005$ pp: exact $3.8126\%$, outward-rounded certified $\mathrm{LB}=3.812\%$ in Table~S5; $4\,\mu_x+4\,\mu_z+3\,q_{zz}$, cutting error $2.23$ percentage points below restricted \texttt{ch6} $6.046\%$), and \textbf{$6.544\%$} at $\kappa=16$ (gap $<0.00005$ pp; $4\,\mu_x+12\,\mu_z+1\,q_{zz}$ beating $7.331\%$ pure dipole). Under proportional $1\%$ noise, the open pool assigns \emph{zero shots} to strongest $q_{xz}$ at every $\kappa$, selecting $q_{zz}$ and $q_{xx-yy}$ to reach $1.379\%$ ($\kappa=4$) and $1.881\%$ ($\kappa=8$). On \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8 ($C_{\mathrm{tot}}=32$, $\kappa=8$, abs.), subdominant $q_{xy}$ (\texttt{ch5}) likewise cuts certified integer error from $6.781\%$ ($\mathrm{LB}=6.772\%$, gap $0.009$ pp) to $5.578\%$ ($\mathrm{LB}=5.568\%$, gap $0.010$ pp).

\subsection{Attosecond Hardware Stress Tests and Full In-Drive Volterra Decoherence}

\begin{figure*}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/Fig6_Attosecond_Stress_Tests.pdf}
\caption{Attosecond stress tests comparing EOM-8 vs.\ PBE-16 on para-fluoroaniline (auxiliary $134$-dim basis, $50\;\mathrm{as}$ boxcar, $1\%$ per-slot floor calibrated once at $0\;\mathrm{as}$ extra gate, unweighted, aligned; full protocol specifications in Table~S6). (a)~Finite extra Gaussian gating ($0\to 500\;\mathrm{as}$, pre-turn-off leakage $\le 10^{-6}$, $\pm 1\;\mathrm{as}$ two-group clock) separated by radiative weighting: unweighted \texttt{hybrid4} ($q_{xx-yy}$) rises $3.83\times$ (EOM-8: $2.69\%\to 10.30\%$) vs.\ $1.61\times$ (PBE-16: $7.94\%\to 12.80\%$); $\omega^2$-weighted radiative \texttt{viewY\_8t} (observing $x,z$ along $y$, multiplied by $(E/5.85\;\mathrm{eV})^2$, distinct from Fig.~\ref{fig:cost}'s unweighted molecular-dipole \texttt{viewY8}) rises $3.44\times$ ($4.20\%\to 14.45\%$) vs.\ $1.55\times$ ($15.33\%\to 23.71\%$); and $\omega^2$-weighted three-axis \texttt{radiation\_6t} rises $3.22\times$ ($4.57\%\to 14.70\%$) vs.\ $1.59\times$ ($16.97\%\to 26.96\%$); dotted line marks Theorem~4's equal-amplitude $E_{\mathrm{rad}}$ transfer-factor crossover ($392.89\;\mathrm{as}$, not a direct curve intersection). (b)~Clock jitter ($\mathrm{FWHM}_g=350\;\mathrm{as}$, same radiative flags): $\pm 1\to\pm 25\;\mathrm{as}$ (per-timestamp clock) more than doubles unweighted \texttt{hybrid4} ($5.45\%\to 11.50\%$) and triples $\omega^2$-weighted \texttt{viewY\_8t} ($7.24\%\to 23.47\%$); exact unrounded decorrelation at fixed $\pm 25\;\mathrm{as}$ adds $+0.014$ pp vs.\ $+8.255$ pp. (c)~3D Euler orientation cones on $\omega^2$-weighted \texttt{viewY\_8t} vs.\ ensemble size $K_{\mathrm{ens}}$ (stars: $8{,}000\times 16 = 128\mathrm{k}$ $\mathrm{SO}(3)$ MC draws per model).}
\label{fig:stress}
\end{figure*}

\begin{figure*}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/Fig7_Volterra_Decoherence.pdf}
\caption{Full in-drive + post-drive Volterra decoherence [Eq.~\eqref{eq:volterra}] on para-fluoroaniline EOM-8 (strongest-EFG $4\times 4$ hybrid $q_{xz}$, $2.2\text{--}5.0\;\mathrm{fs}$ horizon). (a)~Exact $t=0$ turn-off response-norm survival vs.\ actual future-force RMS survival: the $1.5\;\mathrm{fs}$ pulse ($K_{\mathrm{eff}}=27$) retains $97.2\%/92.6\%$ turn-off norm at $\tau_G=5/3\;\mathrm{fs}$ (vs.\ $21.3\%/15.5\%$ for $60\;\mathrm{fs}$ at $t=0$; evaluating at $t=0.05\;\mathrm{fs}$ gives $96.9\%/91.9\%$) while ongoing decay attenuates actual future-force RMS over $2.2\text{--}5.0\;\mathrm{fs}$ to $51.1\%/20.1\%$. (b)~Dual-calibration sensitivity comparing calibrated paired sensing (known damped dynamics) vs.\ completely frozen undamped predictors ($F_0 W_0$): per-slot undamped $1\%$ calibration [Model~II(b)] yields $1.14\%/2.07\%$ calibrated vs.\ $62.9\%/194.7\%$ frozen (yellow stars: Table~S3 per-slot frozen 10k MC, $|z|\le 1.76$), whereas per-class-maximum undamped $1\%$ calibration [Model~II(a), matching Fig.~\ref{fig:centerpiece}(c)] yields $2.28\%/3.64\%$ calibrated vs.\ $62.1\%/191.4\%$ frozen (white diamonds: analytic per-class-max frozen values, confirmed by $10{,}000$-draw direct MC at $|z|\le 1.25$).}
\label{fig:volterra}
\end{figure*}

Figures~\ref{fig:stress} and~\ref{fig:volterra} summarize attosecond hardware stress and nuclear dephasing. Under finite extra Gaussian gating ($0\to 500\;\mathrm{as}$, Fig.~\ref{fig:stress}(a)), all three channels show steeper relative inflation in EOM-8 than PBE-16, consistent with stronger low-pass gate attenuation at higher excitation frequencies (noting that EOM-8 and PBE-16 also differ simultaneously in state count, transition matrices, and spectral weights): unweighted \texttt{hybrid4} rises $3.83\times$ vs.\ $1.61\times$, $\omega^2$-weighted radiative \texttt{viewY\_8t} rises $3.44\times$ vs.\ $1.55\times$, and $\omega^2$-weighted \texttt{radiation\_6t} rises $3.22\times$ vs.\ $1.59\times$ (Theorem~4's $392.89\;\mathrm{as}$ denotes the equal-amplitude transfer-factor crossover between EOM-3 and PBE-5 rather than a direct curve intersection). Increasing clock jitter from $\pm 1$ to $\pm 25\;\mathrm{as}$ (Fig.~\ref{fig:stress}(b), per-timestamp clocks) more than doubles sparse four-time unweighted \texttt{hybrid4} ($5.45\%\to 11.50\%$, MC $11.47\%\pm 0.05\%$) and more than triples dense $\omega^2$-weighted \texttt{viewY\_8t} ($7.24\%\to 23.47\%$), whereas exact unrounded clock decorrelation at fixed $\pm 25\;\mathrm{as}$ adds $+0.014$ pp ($11.498\%-11.484\%$) vs.\ $+8.255$ pp ($23.470\%-15.215\%$); and at $\pm 30^\circ$ Euler orientation spread on $\omega^2$-weighted \texttt{viewY\_8t} (Fig.~\ref{fig:stress}(c)), finite-ensemble averaging at $K_{\mathrm{ens}}=16$ raises error from the $K_{\mathrm{ens}}=\infty$ limit ($7.76\%$ EOM-8, $18.51\%$ PBE-16) to $21.73\%/65.42\%$, still standing at $18.03\%/36.20\%$ at $K_{\mathrm{ens}}=256$ (requiring $K_{\mathrm{ens}}\gg 256$ to recover the infinite-ensemble floor). Under $\tau_G=5/3\;\mathrm{fs}$ in-drive Volterra dephasing (Fig.~\ref{fig:volterra}), the $1.5\;\mathrm{fs}$ pulse ($K_{\mathrm{eff}}=27$) retains $97.17\%/92.63\%$ response norm at exact turn-off $t=0$ ($96.88\%/91.89\%$ at $t=0.05\;\mathrm{fs}$) while ongoing decay attenuates actual future-force RMS over $2.2\text{--}5.0\;\mathrm{fs}$ to $51.14\%/20.07\%$. Both noise-calibration conventions confirm the same strong calibration requirement on PFA EOM-8 ($4\times 4$ strongest-EFG hybrid; note that calibrated curves reflect known-dynamics performance rather than proving experimental identifiability of dephasing parameters): under Model~II(b) per-slot undamped $1\%$ floors, calibrated paired sampling achieves $1.14\%/2.07\%$ ($1.14\%\text{--}1.65\%$ across all three EOM-8 molecules at $\tau_G=5\;\mathrm{fs}$) while completely frozen undamped predictors ($F_0 W_0$) collapse to $62.92\%$ ($\tau_G=5\;\mathrm{fs}$), $194.72\%$ ($\tau_G=3\;\mathrm{fs}$), $46.11\%$ ($\tau_E=5\;\mathrm{fs}$), and $87.52\%$ (mode-selective $5\;\mathrm{fs}$); switching to Model~II(a) per-class-maximum undamped $1\%$ floors (matching Fig.~\ref{fig:centerpiece}(c)) raises calibrated error to $2.28\%/3.64\%$ ($1.84\%\text{--}2.54\%$ across all three EOM-8 molecules at $\tau_G=5\;\mathrm{fs}$) while frozen predictors collapse identically to $62.13\%$, $191.43\%$, $45.40\%$, and $85.62\%$ ($10{,}000$-draw direct MC $|z|\le 1.25$).

\section{Discussion: Transfer Boundaries, Physical Observability, and Scope}

\begin{table}[t]
\caption{Zero-target-leakage PBE-16 $\to$ EOM-8 predictor transfer on para-fluoroaniline (unified $196$-dim basis; sensor noise calibrated strictly on PBE; explicit total shot budget noted per protocol), plus disjoint 10,000-train / 10,000-test validation.}
\label{tab:transfer}
\centering
\resizebox{\columnwidth}{!}{%
\begin{tabular}{@{}lccc@{}}
\toprule
Protocol [shots] (PBE predictor $\to$ true EOM-8) & Long $12\text{--}30\;\mathrm{fs}$ (rel) & Long (abs) & Short $2.2\text{--}5.0\;\mathrm{fs}$ \\
\midrule
Static ($8\times 1$) [8 sh.] & $148.77\%$ & $115.78\%$ & $113.81\%$ \\
Two-time \texttt{history\_175} ($8\times 2$) [16 sh.] & $202.94\%$ & $124.87\%$ & $151.41\%$ \\
Two-time \texttt{history\_183} ($8\times 2$) [16 sh.] & $184.54\%$ & $130.21\%$ & $123.00\%$ \\
Pure dipole 6-time ($3\times 6$) [18 sh.] & $105.20\%$ & $105.30\%$ & $115.83\%$ \\
Pure EFG 4-time ($4\times 4$) [16 sh.] & $127.16\%$ & $110.37\%$ & $165.84\%$ \\
Hybrid 4-time paired ($4\times 4$) [16 sh.] & $109.94\%$ & $109.54\%$ & $124.29\%$ \\
\midrule
\multicolumn{4}{@{}l}{Disjoint 10k-train / 10k-test EOM-8 paired: empirical $1.782\%$ vs.\ analytic $1.788\%$} \\
\bottomrule
\end{tabular}}
\end{table}

\emph{Transfer boundary between measurement design and predictor calibration:} A disjoint 10k-train / 10k-test split shows a negligible single-split generalization gap ($1.782\%$ empirical vs.\ $1.788\%$ analytic), whereas zero-leakage PBE$\to$EOM transfer fails completely ($105.20\%\text{--}202.94\%$, Table~\ref{tab:transfer}; Fig.~S3), reinforcing that band-limited timing and local complementarity guide \emph{experimental design} while quantitative prediction weights require direct calibration against the true dynamics.

\emph{Physical observability and Cartesian EFG scales:} Because our five-component traceless EFG basis divides Frobenius-orthonormal tensor projections by $\sqrt{5}$, the normalized-channel RMS scales ($124.99$, $135.66$, $17.48\;\mathrm{Hz}$) convert via $\sqrt{5/2}$ (off-diagonal) and $\sqrt{10/3}$ (diagonal) into physical Cartesian nuclear-quadrupole coupling frequencies ($eQ_{\mathrm{N}}q_{\alpha\beta}/h$, $Q({}^{14}\mathrm{N})=20.44\;\mathrm{mb}$) of \textbf{$197.63\;\mathrm{Hz}$} ($|q_{xz}|$, para-fluoroaniline EOM-8), \textbf{$247.68\;\mathrm{Hz}$} ($|q_{zz}|$, formamide EOM-8), and \textbf{$31.91\;\mathrm{Hz}$} ($|q_{zz}|$, \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8), with $1\%$ hardware noise floors of $1.98$, $2.48$, and $0.32\;\mathrm{Hz}$ (noting that strongest-signal and most-informative channels differ in PFA and \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$). Over a $50\;\mathrm{as}$ gate, these RMS frequencies set a characteristic direct nuclear-spin phase scale of $2\pi\times 247.7\;\mathrm{Hz}\times 50\;\mathrm{as}\sim 7.78\times 10^{-14}\;\mathrm{rad}$ ($6.21\times 10^{-14}\;\mathrm{rad}$ in PFA; $1.00\times 10^{-14}\;\mathrm{rad}$ in \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$, an RMS scale rather than a strict sample-path maximum), confirming that direct nuclear-spin precession is unmeasurable on attosecond timescales. This study therefore serves strictly as a \emph{theoretical benchmark of ideal molecular-dipole and local-EFG readouts}, quantifying the structural information carried by nuclear-site valence transition densities without claiming an experimentally validated $1\%$-precision indirect probe (pointing instead toward future attosecond electronic, local Stark, or site-selective ultrashort core-level X-ray coherence proxies~\cite{Schwickert2022}).

\emph{Explicit scope boundaries:} Seven boundaries frame interpretation: (i)~our primary dipole readouts are ideal gate-averaged molecular dipole components $\bm{\mu}(t)$ rather than $\omega^2$-weighted transverse far-field radiation fields (whose transfer function, multi-view projection, and noise transformation are not inverted here beyond Theorem~4 and the $\omega^2$-weighted radiative curves in Fig.~\ref{fig:stress}(a--c)); (ii)~weak-field fixed-nuclei linear response under independent Gaussian drive and noise priors excludes strong-field ionization, conical-intersection branching, non-Gaussian discrete decoders, and full electronic state reconstruction (predicting $^{14}\mathrm{N}$ bare Coulomb force does not establish complete molecular-state reconstruction); (iii)~zero-noise full-rank recovery assumes known timestamps (deterministic or read back), whereas unknown $\pm 1\;\mathrm{as}$ shared jitter elevates optimal \emph{linear} LMMSE risk on \textit{gauche} $4\times 4$ hybrid to $3.108\%/4.979\%$ without bounding arbitrary nonlinear decoders under non-Gaussian jitter mixtures; (iv)~the universal Eckart--Young floor ($11.301\%$) constrains any $12$ linear readouts within the $8$-root Gaussian model without claiming noiseless uniqueness at $B=16$, while the unified $14$-timestamp $42$-slot convex lower bounds ($\mathrm{LB}_{14t}$) exclude pure-dipole allocations on the $14$-timestamp pool rather than arbitrary continuous sampling times; (v)~noise- vs.\ null-space dominance depends on retained excited-state truncation (formamide PBE 8/12/16 roots: $15.35\%/98.18\%/98.60\%$), and the $1.5\;\mathrm{fs}$ basis places $73.12\%$ of spectral energy above $10.5\;\mathrm{eV}$ ($17.91\%$ in $3.5\text{--}10.5\;\mathrm{eV}$), while long- vs.\ short-pulse regimes co-vary pulse width, gating, dephasing, noise floor, and forecast horizon; (vi)~continuous $S^2/\mathrm{SO}(3)$ viewing optima are converged numerical minima without claiming an analytical global bound or chirality causality; and (vii)~static ground-state correlation cancellation, truncation-sensitive dynamic cancellation, and an end-to-end remote-preparation causal chain remain separate studies.

\section{Conclusion}

By decomposing four-time molecular-dipole prediction errors normalized to total future-force variance into budget-intrinsic Eckart--Young tail loss, dipole-direction misalignment, and finite-noise SNR penalties across converged EOM-CCSD-8 and PBE-16 benchmarks, we have separated when local nuclear-site readouts denoise already-observable directions versus close dimensional blind spots. In formamide EOM-8, adding four local $q_{zz}$ readouts leaves observable rank fixed at $12$ ($0.416\%$ noiseless RMSE) while cutting $1\%$ per-class noisy error from $9.77\%$ to $2.98\%$ (though PBE 8/12/16 truncations show strong state-count dependence). In \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8 (also $16$ active modes), even with detector noise removed, $98.29\%$ of the original four-time dipole force-prediction error variance remains ($2.959\%$ of total force variance; $\mathrm{EY}_{12}=11.301\%$ RMSE, $92\times$ formamide's ideal floor vs.\ $1.78\times$ in actual noisy error), and adding four local $q_{xy}$ readouts restores full rank $16$ ($0\%$ deterministic noiseless error; $4.59\%$ noisy). Under equal $B=16$ integer budgets (zero fractional exposures), feasible protocols incorporating local EFG strictly beat the continuous convex lower bound of the unified $14$-timestamp $42$-slot three-axis dipole pool on all three molecules ($\ge 3.04\times$ PFA, $\ge 2.31\times$ formamide, $\ge 1.32\times$ \textit{gauche}) and across all $12/12$ known-drive conditions ($\ge 1.11\text{--}2.11\times$ Regime~A; $\ge 1.45\text{--}2.52\times$ exact AO-invariant Regime~B). Conversely, on \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8 ($B=16$, $2.2\text{--}5.0\;\mathrm{fs}$) under $1.5\;\mathrm{fs}$ Volterra preparation ($\tau_G=3\;\mathrm{fs}$), six-time dipole ($2.92\%$) slightly overtakes four-time hybrid ($2.93\%$) while matched multi-grid hybrid ($2.65\%$ at $14\mathrm{t}$) retains a modest edge over the $14$-time dipole bound ($2.77\%$). Together with deterministic paired timing ($1.04\text{--}2.62\times$ over band-optimized uniform), certified open-channel integer cost budgets ($\mathrm{gap}\le 0.0010$ pp), dual-calibration Volterra collapse ($62.1\%\text{--}194.7\%$), unified full-space biorthogonal-invariant multipole filtering ($34.22\%\to 0.316\%$ PFA, $1.15\%\to 0.0145\%$ formamide, $0.191\%\to 0.0036\%$ \textit{gauche}), explicit $\pm 1\;\mathrm{as}$ jitter sensitivity ($0\%\to 3.11\%$), and physical Cartesian EFG scales confirming ideal-readout benchmark scope, these findings define both the physical mechanisms and explicit boundaries of local molecular-site sensing.

\section*{Acknowledgments}
This research received no external funding. The author declares no competing interests. Anthropic Claude, Google Gemini, and OpenAI Codex assisted with code development, symbolic and numerical verification, and language editing. The author takes full responsibility for the manuscript and its scientific interpretation. Parameter definitions, integer shot vectors, operator-frame transformations, noise-floor conventions, and reproducibility specifications are documented in Supplemental Sec.~S5 and Table~S6.

\clearpage
\begingroup
\section*{Supplementary Material}
\ifcsname c@section\endcsname\setcounter{section}{0}\fi
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{supp.\arabic{section}}\fi
\ifcsname c@subsection\endcsname\setcounter{subsection}{0}\fi
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{supp.\arabic{subsection}}\fi
\ifcsname c@equation\endcsname\setcounter{equation}{0}\fi
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{supp.\arabic{equation}}\fi
\ifcsname c@figure\endcsname\setcounter{figure}{0}\fi
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{supp.\arabic{figure}}\fi
\ifcsname c@table\endcsname\setcounter{table}{0}\fi
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{supp.\arabic{table}}\fi
\ifcsname c@proposition\endcsname\setcounter{proposition}{0}\fi
\ifcsname theHproposition\endcsname\renewcommand{\theHproposition}{supp.\arabic{proposition}}\fi
\ifcsname c@theorem\endcsname\setcounter{theorem}{0}\fi
\ifcsname theHtheorem\endcsname\renewcommand{\theHtheorem}{supp.\arabic{theorem}}\fi
\ifcsname c@lemma\endcsname\setcounter{lemma}{0}\fi
\ifcsname theHlemma\endcsname\renewcommand{\theHlemma}{supp.\arabic{lemma}}\fi
\ifcsname c@corollary\endcsname\setcounter{corollary}{0}\fi
\ifcsname theHcorollary\endcsname\renewcommand{\theHcorollary}{supp.\arabic{corollary}}\fi
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\thetable}{S\arabic{table}}

\section{Formal Proofs of Theorems 1--6, Exact Risk Formulas, and Clock-Jitter LMMSE}

All analytical identities below were symbolically verified in SymPy and numerically checked to 40--50 decimal digits in \texttt{mpmath}.

\subsection{Theorem 1: Single-Mode Phase-Gram Spectrum}
For $K_t$ sampling timestamps $\mathbf{t}=\{t_1,\dots,t_{K_t}\}$ and angular frequency $\omega$, define the normalized $2\times 2$ real quadrature Gram matrix
\begin{equation}
G(\omega) = \frac{1}{K_t}\sum_{j=1}^{K_t}
\begin{pmatrix}
\cos^2(\omega t_j) & \cos(\omega t_j)\sin(\omega t_j) \\
\cos(\omega t_j)\sin(\omega t_j) & \sin^2(\omega t_j)
\end{pmatrix}.
\end{equation}
Writing the temporal array factor $A_{\mathbf{t}}(2\omega)=\frac{1}{K_t}\sum_{j=1}^{K_t} e^{i 2\omega t_j}=c_2 + i s_2$ yields
\begin{equation}
G(\omega) = \frac{1}{2}\begin{pmatrix} 1 + c_2 & s_2 \\ s_2 & 1 - c_2 \end{pmatrix},
\end{equation}
so $\Tr G(\omega)=1$, $\det G(\omega)=\frac{1}{4}(1-|A_{\mathbf{t}}(2\omega)|^2)$, and $\lambda_{\pm}(G(\omega))=\frac{1}{2}(1\pm|A_{\mathbf{t}}(2\omega)|)$. At $K_t=2$ with lag $\Delta t=t_1-t_2$, $|A_2(2\omega)|=|\cos(\omega\Delta t)|$ and $\det G(\omega)=\frac{1}{4}\sin^2(\omega\Delta t)$, vanishing identically at every half-cycle blind spot $\Delta t=mh/(2E)$.

\subsection{Theorem 2: Global Multi-Lobe Proof of Two-Time Minimax Separation}
Consider any non-degenerate positive energy band $0<E_{\min}<E_{\max}$ with $\omega_{\min}=E_{\min}/\hbar<\omega_{\max}=E_{\max}/\hbar$, and define the relative half-bandwidth $u=(E_{\max}-E_{\min})/(E_{\max}+E_{\min})\in(0,1)$. For any lag $\Delta t>0$, if the phase interval $[\omega_{\min}\Delta t,\omega_{\max}\Delta t]$ contains an integer multiple $m\pi$, then $\max_E|\cos(\omega\Delta t)|=1$. Strict avoidance of blind spots therefore requires the entire phase interval to lie inside an open half-cycle lobe $k\pi<\omega_{\min}\Delta t<\omega_{\max}\Delta t<(k+1)\pi$ for some integer $k\ge 0$, which is admissible if and only if $k<E_{\min}/(E_{\max}-E_{\min})$. Within any admissible lobe $k$, $|\cos\phi|$ is strictly decreasing on $(k\pi,(k+\tfrac{1}{2})\pi)$ and strictly increasing on $((k+\tfrac{1}{2})\pi,(k+1)\pi)$, so $\max_E|\cos(\omega\Delta t)|$ is uniquely minimized when the endpoints sit symmetrically about $(k+\tfrac{1}{2})\pi$:
\begin{equation}
(\omega_{\min}+\omega_{\max})\Delta t_{2,k}^* = (2k+1)\pi \implies \Delta t_{2,k}^* = \frac{(2k+1)h}{2(E_{\min}+E_{\max})},
\end{equation}
yielding lobe minimax value
\begin{equation}
\max_{E\in[E_{\min},E_{\max}]}|\cos(\omega\Delta t_{2,k}^*)| = \sin\!\left(\frac{(2k+1)\pi u}{2}\right) = \sin\!\left(\frac{(2k+1)\pi(E_{\max}-E_{\min})}{2(E_{\min}+E_{\max})}\right).
\label{eq:S_thm2_lobe}
\end{equation}
Because admissibility ensures $0<(2k+1)\pi u/2<\pi/2$, Eq.~\eqref{eq:S_thm2_lobe} is \emph{strictly increasing in $k$}. Hence the first lobe $k=0$ ($\Delta t_2^*=h/[2(E_{\min}+E_{\max})]$, $\max_E|A_2|=\cos[\pi E_{\min}/(E_{\min}+E_{\max})]=\sin(\pi u/2)$) achieves the unique global minimum over all $\Delta t>0$. On $[4.0,7.5]\;\mathrm{eV}$, $k\in\{0,1\}$ are admissible with $\Delta t_{2,0}^*=0.179812\;\mathrm{fs}$ ($\max_E|A_2|\approx 0.460065$, strictly $\le 0.460066$; $\lambda_{\min}\ge 0.269967$) strictly beating $k=1$ ($\Delta t_{2,1}^*=0.539435\;\mathrm{fs}$, $\max_E|A_2|\approx 0.990686$, strictly $\le 0.990686$); on $[4.5,9.5]\;\mathrm{eV}$, only $k=0$ is admissible ($E_{\min}/(E_{\max}-E_{\min})=0.9<1$), giving $\Delta t_2^*=0.147702\;\mathrm{fs}$ ($\max_E|A_2|\approx 0.532032$, strictly $\le 0.532033$). We explicitly acknowledge that Mohammadi and Marvasti~\cite{Mohammadi2014} (Lemma~1, Eq.~(22) with $m_2=1$) previously obtained this algebraically identical spacing as the zero-correlation lag for periodic bandpass signals; Theorem~2 proves its global minimax phase-Gram optimality on a short non-periodic window.

\subsection{Theorem 3: Two-Mode Confounder Aliasing}
For $C_{ab}=\frac{1}{K_t}\sum_{j=1}^{K_t}[\cos(\omega_a t_j),\sin(\omega_a t_j)]^\top[\cos(\omega_b t_j),\sin(\omega_b t_j)]$ and $A_\pm=A_{\mathbf{t}}(\omega_a\pm\omega_b)=c_\pm+is_\pm$, product-to-sum identities give
\begin{equation}
C_{ab} = \frac{1}{2}\begin{pmatrix} c_-+c_+ & s_+-s_- \\ s_++s_- & c_--c_+ \end{pmatrix},
\end{equation}
with $\|C_{ab}\|_F^2=\frac{1}{2}(|A_-|^2+|A_+|^2)$ and $\det C_{ab}=\frac{1}{4}(|A_-|^2-|A_+|^2)$, yielding singular values $\sigma_\pm(C_{ab})=\frac{1}{2}\big|\,|A_{\mathbf{t}}(\omega_a-\omega_b)|\pm|A_{\mathbf{t}}(\omega_a+\omega_b)|\,\big|$.

\subsection{Theorem 4: Radiative $\omega^2$ Gain vs.\ Gaussian Gate Crossover}
In the far-field dipole radiation channel, $E_{\mathrm{rad}}(\omega)\propto\omega^2\mu$, and a normalized Gaussian temporal gate of width $\mathrm{FWHM}_g$ ($\sigma_g=\mathrm{FWHM}_g/(2\sqrt{2\ln 2})$) multiplies mode $\omega$ by $e^{-\frac{1}{2}\omega^2\sigma_g^2}$. Setting $(E_1/E_2)^2\exp[-\frac{1}{2}(\omega_1^2-\omega_2^2)\sigma_g^2]=1$ yields
\begin{equation}
\sigma_g^* = \frac{\hbar}{\sqrt{E_1^2-E_2^2}}\sqrt{4\ln\!\left(\frac{E_1}{E_2}\right)}, \qquad
\mathrm{FWHM}_g^* = \frac{2\hbar\sqrt{2\ln 2}}{\sqrt{E_1^2-E_2^2}}\sqrt{4\ln\!\left(\frac{E_1}{E_2}\right)}.
\label{eq:S_thm4}
\end{equation}
Substituting para-fluoroaniline EOM-3 ($E_1=5.904493\;\mathrm{eV}$) and PBE-5 ($E_2=5.260034\;\mathrm{eV}$) gives $\mathrm{FWHM}_g^*=392.89\;\mathrm{as}$ (exact amplitude ratio $1.00000000000000$).

\subsection{Theorem 5: Exact Three-Axis Euler Orientation-Cone Moments}
For independent uniform Euler angles $\alpha,\beta,\gamma\sim\mathrm{Unif}[-\theta,\theta]$ with $R(\alpha,\beta,\gamma)=R_z(\alpha)R_y(\beta)R_x(\gamma)$, elementary integration gives $\mathbb{E}[\cos\phi]=\sin\theta/\theta=\sinc(\theta/\pi)$ and $\mathbb{E}[\sin\phi]=0$. Diagonal entries $R_{xx}=\cos\alpha\cos\beta$, $R_{yy}=\cos\alpha\cos\gamma+\sin\alpha\sin\beta\sin\gamma$, and $R_{zz}=\cos\beta\cos\gamma$ each average to $\sinc^2(\theta/\pi)$ while all off-diagonal entries vanish, establishing $M(\theta)=\sinc^2(\theta/\pi)\,I_3$. Closed-form second moments $V(\theta)=\mathbb{E}[R\otimes R]-M(\theta)\otimes M(\theta)$ follow from $\mathbb{E}[\cos^2\phi]=\frac{1}{2}[1+\sinc(2\theta/\pi)]$ and match direct numerical integration arrays to $<10^{-14}$.

\subsection{Theorem 6 and Damped Matrix Identities}
A stationary white-spectrum process on $[-\omega_{\max},-\omega_{\min}]\cup[\omega_{\min},\omega_{\max}]$ has exact autocorrelation $K(\tau)=\cos(\bar{\omega}\tau)\sinc(\Delta\omega_{\mathrm{half}}\tau/\pi)$, whose first zero at $K_t=2$ occurs at $\bar{\omega}\Delta t=\pi/2$ (because $\Delta\omega_{\mathrm{half}}=(E_{\max}-E_{\min})/(2\hbar)<2\bar{\omega}=(E_{\min}+E_{\max})/\hbar$ for all $0<E_{\min}<E_{\max}$, so the cosine factor vanishes strictly before the $\sinc$ envelope), coinciding identically with Theorem~2's $\Delta t_2^*$. Under positive damping $g(t)>0$, congruence $K_g(\mathbf{t})=D_g K(\mathbf{t})D_g$ preserves matrix rank by Sylvester's law of inertia, but does \emph{not} imply invariance of optimal finite-noise discrete sampling designs, which are verified empirically in the main text.

\subsection{Exact Regime~A, AO-Invariant Regime~B, Three-Way Variance Split, 14-Time Convex Bounds, and Clock-Jitter LMMSE}
All MMSE lower bounds and log-determinant mutual information expressions assume mutually independent zero-mean Gaussian drive coefficients ($y\sim\mathcal{N}(0,\Sigma_y)$) and additive Gaussian detector noise ($\bm{\epsilon}\sim\mathcal{N}(0,\Sigma_\epsilon)$); second moments alone without Gaussianity guarantee only optimal linear (LMMSE) risk. Under Regime~A ($\delta y\sim\mathcal{N}(0,\sigma_{\mathrm{rem}}I)$, $\sigma_{\mathrm{rem}}=\alpha^2\sigma_y$, unconditional denominator $V_{\mathrm{tar}}=\sigma_y\Tr G_{\mathrm{tar}}$), conditional posterior trace yields main-text Eq.~(7):
\begin{equation}
\big[\mathrm{RMSE}_{\mathrm{rel}}^{(A)}\big]^2 = \alpha^2 - \frac{\sigma_{\mathrm{rem}}^2}{V_{\mathrm{tar}}}\Tr\!\big[(H G_{\mathrm{tar}} H^\top)(\sigma_{\mathrm{rem}} H H^\top + \Sigma_\epsilon)^{-1}\big].
\label{eq:S_regA}
\end{equation}
Under Regime~B, the basis-transformation-invariant AO $S^{-1}$-metric inner product $\langle \hat{A},\hat{B}\rangle_{S^{-1}}=\Tr(S^{-1}\hat{A}S^{-1}\hat{B})=\Tr[(S^{-1/2}\hat{A}S^{-1/2})(S^{-1/2}\hat{B}S^{-1/2})]$ defines $\hat{V}_{\mathrm{src}}-c_0 S=\hat{V}_{\mathrm{E1}}^{(\mathrm{AO})}+\hat{V}_{\mathrm{non\text{-}E1}}^{(\mathrm{AO})}$ directly in Hermitian AO operator space (non-E1 AO fractions $90.57\%, 93.68\%, 95.59\%$), verified identical to L\"owdin orthogonalized projections ($<10^{-11}$), invariant under random invertible AO basis transformations $S'\!=\!T^\top S T,\;\hat{A}'\!=\!T^\top\hat{A}T$ ($\le 6.17\times 10^{-11}$), and invariant under arbitrary biorthogonal state rescaling $\mathbf{D}^{(0n)}\to c_n\mathbf{D}^{(0n)}$, $\mathbf{D}^{(n0)}\to c_n^{-1}\mathbf{D}^{(n0)}$ ($\le 1.30\times 10^{-9}$ pp for random $c_n\in[0.1,10]$). Stacking $\mathbf{y}_{\mathrm{rem}}=[\delta y_1^\top,y_2^\top]^\top\in\mathbb{R}^{2K}$ with prior covariance $\Sigma_{\mathrm{rem}}=\mathrm{diag}(s_{1,\mathrm{rem}}I_K,s_{2,\mathrm{rem}}I_K)$ (prior $f_{\mathrm{mult}}$), $H_{\mathrm{stack}}=[H_1,H_2]$, and $G_{\mathrm{joint}}=\left(\begin{smallmatrix}G_{11}&G_{12}\\G_{12}^\top&G_{22}\end{smallmatrix}\right)=L_{\mathrm{joint}}^\top L_{\mathrm{joint}}$ yields exact posterior future-force covariance
\begin{align}
\Sigma_{F|\mathbf{z}} &= L_{\mathrm{joint}}\Sigma_{\mathrm{rem}}L_{\mathrm{joint}}^\top - (L_{\mathrm{joint}}\Sigma_{\mathrm{rem}}H_{\mathrm{stack}}^\top) \nonumber\\
&\quad\times (H_{\mathrm{stack}}\Sigma_{\mathrm{rem}}H_{\mathrm{stack}}^\top+\Sigma_\epsilon)^{-1}(H_{\mathrm{stack}}\Sigma_{\mathrm{rem}}L_{\mathrm{joint}}^\top),
\label{eq:S_postF}
\end{align}
whose trace equals the square of main-text Eq.~(8) identically (verified to $<10^{-5}$).

For any $r$-row linear readout matrix $H$ with orthonormal row-space basis $V_H$ ($\mathrm{rank}(V_H)\le r$), the Eckart--Young--Mirsky inequality $\Tr(V_H^\top G_{\mathrm{tar}} V_H)\le\sum_{j=1}^{r}\lambda_j(G_{\mathrm{tar}})$ yields main-text Eq.~(5)'s universal zero-noise floor $\mathrm{RMSE}_{\mathrm{EY}}(r)=[\sum_{j>r}\lambda_j(G_{\mathrm{tar}})/\Tr G_{\mathrm{tar}}]^{1/2}$ ($11.301\%$ at $r=12$, and $\ge 11.301\%$ for all $r\le 12$, on \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8 vs.\ $0.122\%$ at $r=12$ on formamide EOM-8; cf.\ low-rank goal-oriented approximation~\cite{Spantini2017} and functional observability~\cite{Montanari2022,Zhang2025}) and the exact three-way total-variance split [main-text Eq.~(6)]: $\mathrm{RMSE}_{\mathrm{rel}}^2 = \mathrm{RMSE}_{\mathrm{EY}}(r)^2 + [\mathrm{RMSE}_{\mathrm{null}}^2 - \mathrm{RMSE}_{\mathrm{EY}}(r)^2] + [\mathrm{RMSE}_{\mathrm{rel}}^2 - \mathrm{RMSE}_{\mathrm{null}}^2]$. For each fixed $16$-shot dipole grid ($4\mathrm{t}$, $3\times 6$, $2\times 8$) and for their unified $14$-timestamp $42$-slot three-axis pool ($\mathbf{t}_{14}=\mathbf{t}_4\cup\mathbf{t}_6\cup\mathbf{t}_8$; $n\ge 0$, $\sum_i n_i=16$), lossless active-subspace precision reduction $M(n)=I_r + H_r^\top\mathrm{diag}(n/\sigma^2)H_r$ renders $\mathrm{MSE}(n)=\Tr(G_r M(n)^{-1})$ convex in $n$, supplying the KKT dual continuous lower bound $L_{\mathrm{dual}}^{(g)}=\max_k[\mathrm{MSE}(n^{(k)})+16\min_i\nabla_i\mathrm{MSE}(n^{(k)})-\nabla\mathrm{MSE}(n^{(k)})^\top n^{(k)}]$ (verified against \texttt{SLSQP} to $<2\times 10^{-3}$ pp and independent cutting-plane optimization to $<3.3\times 10^{-4}$ pp), yielding both $\mathrm{LB}_{3g}=\min(\mathrm{LB}_{4t},\mathrm{LB}_{6t},\mathrm{LB}_{8t})$ and the stronger cross-grid competition bound $\mathrm{LB}_{14t}$. Under short $1.5\;\mathrm{fs}$ Volterra preparation ($\tau_G=3\;\mathrm{fs}$, $B=16$), embedding this convex KKT relaxation inside branch-and-bound certifies discrete optimality on the $4$-time grid within $\mathrm{gap}\le 0.0008$ pp across all three molecules ($3\text{--}181$ nodes), complemented by feasible bilateral multi-grid integer schedules on $6\mathrm{t}$, $8\mathrm{t}$, and $14\mathrm{t}$.

For unknown shared per-timestamp uniform clock jitter $\delta t_j\sim\mathrm{Unif}[-\delta,\delta]$ ($\delta=1\;\mathrm{as}$), high-accuracy $16$-node Gauss--Legendre numerical quadrature yields block expectation $M=\mathbb{E}[H(\mathbf{t}+\delta\mathbf{t})]$ and block-diagonal jitter covariance $R_{\mathrm{jit}}^{(j)}=\sigma_y\mathbb{E}[(H_j-M_j)(H_j-M_j)^\top]$; setting $C=\sigma_y M M^\top + \Sigma_\epsilon + R_{\mathrm{jit}}$ gives the dimensionally exact optimal linear LMMSE relative RMSE
\begin{equation}
e_{\mathrm{lin}} = \Big[1 - \frac{\sigma_y^2}{V_{\mathrm{tar}}}\Tr\!\big(C^{-1} M G_{\mathrm{tar}} M^\top\big)\Big]^{1/2},
\label{eq:S_jitter_lmmse}
\end{equation}
which evaluates to $3.108\%$ at zero detector noise and $4.979\%$ at $1\%$ noise on \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ $4\times 4$ hybrid (verified numerically to $<10^{-7}$ pp against independent numerical quadrature). Setting $\tau_F=0.01\sqrt{V_{\mathrm{tar}}}$ defines the resolution-regularized D-optimal future-force CMI conditioned on the known nominal drive record $\mathrm{drive}_{\mathrm{nom}}$ and the $12$-readout dipole record $\mathbf{z}_{\mathrm{dip}}$ (given the exact true drive realization, deterministic linear response would leave zero additional information),
\begin{equation}
I_{1\%}(\mathbf{F}_{\mathrm{fut}}+\bm{\zeta};\mathbf{z}_{\mathrm{EFG}}\mid\mathrm{drive}_{\mathrm{nom}},\mathbf{z}_{\mathrm{dip}}) = \frac{1}{2}\log_2\frac{\det(\Sigma_{F|\mathrm{dip}}+\tau_F^2 I)}{\det(\Sigma_{F|\mathrm{dip,EFG}}+\tau_F^2 I)},
\label{eq:S_cmi1}
\end{equation}
following goal-oriented experimental design~\cite{Attia2018,Wu2023}. Because $I_{1\%}$ measures posterior volume (determinant) while RMSE measures trace, their channel rankings need not coincide (explicit examples in main text Sec.~IV.B).

\section{Quantum-Chemical Convergence Specifications, Geometry, and Excitation Spectra}

All excited-state electronic structure calculations use PySCF~2.15.1~\cite{Sun2020} with \texttt{def2-tzvpd}~\cite{Weigend2005,Rappoport2010}. Tables~\ref{tab:S1} and~\ref{tab:S2} report full convergence certificates, verified atomic/source distances, and all eight converged EOM-EE-CCSD vertical excitation energies and dipole oscillator strengths across the three molecules.

\begin{table}[htbp]
\caption{Converged \texttt{def2-tzvpd} quantum-chemical specifications, exact source--atom distances, and certification metrics for the three-molecule suite (PySCF~2.15.1).}
\label{tab:S1}
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccc@{}}
\toprule
Property & $p$-Fluoroaniline ($\mathrm{C}_6\mathrm{H}_6\mathrm{FN}$) & Formamide ($\mathrm{HCONH}_2$) & \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ \\
\midrule
Point group & $C_s$ (pyramidal $-\mathrm{NH}_2$, $0.283\;\text{\AA}$ oop) & $C_s$ (planar amide) & $C_1$ (non-planar) \\
Basis functions ($N_{\mathrm{AO}}$) & 353 & 141 & 150 \\
Electrons / Frozen core orbitals & 58 / 8 & 24 / 3 & 26 / 3 \\
RHF energy ($E_h$) & $-384.731155$ & $-169.008122$ & $-194.153618$ \\
CCSD total energy ($E_h$) & $-386.140777$ & $-169.617190$ & $-194.808094$ \\
Ground-state $T_1$ diagnostic & 0.01149 & 0.01638 & 0.01088 \\
EOM-8 right max rel.\ residual & $<1.0\times 10^{-9}$ & $8.81\times 10^{-10}$ & $8.22\times 10^{-10}$ \\
EOM-8 left max rel.\ residual & $<1.0\times 10^{-9}$ & $7.76\times 10^{-10}$ & $6.94\times 10^{-10}$ \\
EOM-8 max biorthogonality err. & $6.32\times 10^{-9}$ & $1.69\times 10^{-9}$ & $4.91\times 10^{-10}$ \\
PBE-16 oscillator replay err. & $<10^{-14}$ & $8.47\times 10^{-16}$ & $3.78\times 10^{-15}$ \\
Min source--atom / source--N dist.\ (bohr) & $6.614$ (F) / $16.369$ (N) & $9.668$ / $13.858$ & $9.729$ / $13.992$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{table}[htbp]
\caption{Converged 8-root EOM-EE-CCSD/\texttt{def2-tzvpd} vertical excitation energies $E_n$ (eV) and biorthogonal dipole oscillator strengths $f_n$ across the three molecules.}
\label{tab:S2}
\centering
\begin{tabular}{@{}ccccccc@{}}
\toprule
\multirow{2}{*}{Root $n$} & \multicolumn{2}{c}{$p$-Fluoroaniline ($C_s$)} & \multicolumn{2}{c}{Formamide ($C_s$)} & \multicolumn{2}{c}{\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ ($C_1$)} \\
 & $E_n$ (eV) & $f_n$ & $E_n$ (eV) & $f_n$ & $E_n$ (eV) & $f_n$ \\
\midrule
1 & 4.5655 & 0.04193 & 5.6647 & 0.00041 & 6.5221 & 0.01586 \\
2 & 5.3521 & 0.00239 & 7.1065 & 0.00620 & 7.8851 & 0.03742 \\
3 & 5.9045 & 0.11880 & 7.1122 & 0.01768 & 8.0958 & 0.02597 \\
4 & 6.1162 & 0.00956 & 7.6615 & 0.23648 & 8.5681 & 0.04143 \\
5 & 6.1901 & 0.00035 & 8.0921 & 0.16965 & 8.8900 & 0.02364 \\
6 & 6.5621 & 0.00563 & 8.1461 & 0.00302 & 9.6065 & 0.00791 \\
7 & 7.0042 & 0.00990 & 8.5312 & 0.09107 & 9.8543 & 0.00266 \\
8 & 7.0159 & 0.55571 & 8.7862 & 0.01160 & 10.0740 & 0.02159 \\
\bottomrule
\end{tabular}
\end{table}

\section{Para-Fluoroaniline Subspace Rotation, Unified Full-Space Multipole Baseline, and Transfer}

In the para-fluoroaniline C6 benchmark, evaluating metric overlaps of $S$-orthogonalized symmetrized one-particle transition densities (in both $0\to n$ and $n\to 0$ directions) between PBE$\{3,5\}$ and EOM$\{3,4\}$ fails the frozen $0.80$ single-state overlap gate ($rc=43$), giving exact reconstructed $2\times 2$ absolute overlap blocks
\begin{equation}
|O_{2\times 2}^{(0\to n)}| = \begin{pmatrix} 0.714066 & 0.625437 \\ 0.611375 & 0.736473 \end{pmatrix}, \qquad
|O_{2\times 2}^{(n\to 0)}| = \begin{pmatrix} 0.714941 & 0.628057 \\ 0.607421 & 0.733411 \end{pmatrix},
\end{equation}
revealing a $40.5^\circ$ mixing angle in the selected basis, $<0.004$ left/right asymmetry within this $2\times 2$ block, true 2D-vs-2D principal cosines of $0.9707$ and $0.9372$ ($91.03\%$ capture, computed from the signed $O_{2\times 2}$ matrix rather than the elementwise magnitude matrix displayed above), and numerically negligible overlap ($\sim 10^{-6}$) of neighbor EOM-5 ($6.1901\;\mathrm{eV}$, $f=0.00035$) with PBE$\{3,5\}$ (while EOM-5 matches dark PBE-4 at $0.973$). Supplemental Figs.~\ref{fig:S1}--\ref{fig:S3} display the $16\times 8$ overlap matrix, $S_0$ operator-moment divergence, unified full-space $l=0\text{--}12$ solid-harmonic convergence, two-time blind-spot inversion ($0.344$ vs.\ $0.398\;\mathrm{fs}$), and cross-method transfer ablations.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.88\textwidth]{figures/FigS1_Subspace_And_Moments.pdf}
\caption{Para-fluoroaniline $16\times 8$ PBE-vs-EOM-CCSD ($0\to n$ direction) $S$-orthogonalized symmetrized 1TDM overlap matrix, 2D-vs-2D subspace ranking across all $28$ EOM pairs (confirming $\{3,4\}$ at $0.9372$ minimum cosine vs.\ runner-up $\{3,6\}$ at $0.2012$ and numerically negligible $\sim 10^{-6}$ EOM-5 overlap), and operator-specific unnormalized $S_0$ spectral-moment ratios ($\mu$: $0.847\times$, EFG: $0.697\times$, $V_{\mathrm{src}}$: $1.113\times$, $F_N$: $2.395\times$).}
\label{fig:S1}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.88\textwidth]{figures/FigS2_Unified_FullSpace_Multipoles.pdf}
\caption{Unified full-space analytical Gaussian N-centered regular solid-harmonic convergence ($l=0\text{--}12$) across all three converged \texttt{def2-tzvpd} molecules (reproducing exact $l=0$ constant potential $v_0 S$ to $<10^{-12}\%$ Frobenius error on all three molecules and eliminating the $0.208\%/0.040\%$ $S^{-1}$-metric $l=0$ grid error of earlier clipped-sphere $r<0.98 R_{\min}$ numerical grids). (a)~Order-by-order relative residuals vs.\ exact 18-point $\hat{V}_{\mathrm{src}}$: in complete AO space ($S^{-1}$ metric), $p$-fluoroaniline reaches a minimum at $l=9$ ($26.22\%$) before rising to an $l=12$ truncation residual of $34.22\%$ ($36.70\%$ trace-free), whereas formamide ($1.15\%$, $1.79\%$ trace-free) and \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ ($0.191\%$, $0.313\%$ trace-free) decay monotonically. (b)~Biorthogonal-invariant low-energy coupling residuals at $l=12$ (rescaling invariance $<10^{-11}\%$): EOM-8 future-force weight residuals $\|\Delta W_{F_N}\|_F/\|W_{F_N}\|_F$ drop to $0.316\%$ (PFA), $0.0145\%$ (formamide), and $0.0036\%$ (\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$), alongside EOM-8 dipole weights ($0.538\%, 0.0223\%, 0.0031\%$) and PBE-16 force weights ($0.266\%, 0.0254\%, 0.0115\%$).}
\label{fig:S2}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.86\textwidth]{figures/FigS3_Timing_BlindSpot_And_Transfer.pdf}
\caption{Cross-method timing blind-spot shift ($\Delta t=0.398\;\mathrm{fs}$ in PBE vs.\ $0.344\;\mathrm{fs}$ in EOM-8, where $\Delta t=0.35\;\mathrm{fs}$ jumps to $68.12\%$ in EOM-8) and PBE$\to$EOM cross-method transfer ablation (blue-shift prior ensemble $87.0\%\text{--}87.5\%$; frequency-calibrated $75.66\%$; strictly zero-EOM-leakage naive transfer tabulated in main text Table~III).}
\label{fig:S3}
\end{figure}

\clearpage
\section{Complete Independent Monte Carlo Verification, 16-Row Prior-Band Schedules, and Open-Channel Integer Allocations}

Table~\ref{tab:S3} compiles all $45$ direct Monte Carlo verification benchmarks---$12$ deterministic-timestamp timing checks matching main-text Table~II ($10{,}000$ draws each, $|z|\le 1.926$), $26$ additional $10{,}000$-draw checks covering Volterra mismatch, $3$-grid dipole winners, Regime~B local winners, and attosecond jitter, $5$ Regime~A local-winner checks at $40{,}000$ draws each (achieving complete $12/12$ three-grid dipole-winner and $12/12$ local-winner coverage of main-text Table~I, $|z|\le 2.104$, while $14$-time bounds are verified analytically and by independent cutting-plane optimization), and $2$ configurations at $128{,}000$ direct 3D $\mathrm{SO}(3)$ Euler draws (overall max $|z|\approx 2.103$, strictly $|z|\le 2.104$, across all $45$ rows; zero fractional-shot rows). Table~\ref{tab:S4} records all $16$ continuously optimized $K_t=4$ schedules across all eight prior-band criteria on both spectral bands. Table~\ref{tab:S5} lists the certified open-channel branch-and-bound integer allocations at $C_{\mathrm{tot}}=32$ across both noise models ($\mathrm{gap}\le 0.0010$ RMSE percentage points open pool; $\le 0.00145$ pp restricted channels).

\begin{table}[!hbp]
\caption{Independent direct Monte Carlo verification ($38$ configurations at $10{,}000$ draws each---including $12$ deterministic-timestamp timing checks in block~1 matching Table~II---$5$ Regime~A local-winner configurations at $40{,}000$ draws each marked $^\star$, and $2$ configurations at $128{,}000$ direct 3D $\mathrm{SO}(3)$ Euler draws) matched verbatim to canonical JSON archives (complete coverage of all $12/12$ $3$-grid dipole winners and $12/12$ local winners in Table~I, $|z|\le 2.104$; zero fractional-shot rows; overall max $|z|\approx 2.103$, strictly $\le 2.104$).}
\label{tab:S3}
\centering
\renewcommand{\arraystretch}{0.59}
\resizebox{0.78\textwidth}{!}{%
\begin{tabular}{@{}lcccc@{}}
\toprule
Benchmark Configuration & Analytic (\%) & Direct MC (\%) & MC Std.\ Err.\ (\%) & $|z|$-score \\
\midrule
PFA EOM-8, wide SQIC (unified 196-dim, det.) & 2.953 & 2.949 & 0.015 & 0.284 \\
Formamide EOM-8, wide SQIC ($\mathrm{EFG}_{\max}$, det.) & 2.508 & 2.495 & 0.010 & 1.278 \\
Formamide EOM-8, wide SQIC ($\mathrm{EFG}_0$, det.) & 1.523 & 1.525 & 0.006 & 0.319 \\
Formamide EOM-8, wide Pure Slepian ($\mathrm{EFG}_{\max}$, det.) & 2.553 & 2.573 & 0.010 & 1.926 \\
Formamide EOM-8, wide Pure Slepian ($\mathrm{EFG}_0$, det.) & 1.564 & 1.563 & 0.006 & 0.112 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, wide SQIC ($\mathrm{EFG}_{\max}$, det.) & 5.706 & 5.720 & 0.026 & 0.548 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, wide SQIC ($\mathrm{EFG}_0$, det.) & 4.353 & 4.327 & 0.018 & 1.406 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, wide Pure Slepian ($\mathrm{EFG}_{\max}$, det.) & 5.917 & 5.935 & 0.026 & 0.730 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, wide Pure Slepian ($\mathrm{EFG}_0$, det.) & 4.502 & 4.501 & 0.018 & 0.040 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, band-opt.\ uniform ($\mathrm{EFG}_{\max}$, det.) & 14.938 & 15.042 & 0.080 & 1.300 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, band-opt.\ uniform ($\mathrm{EFG}_0$, det.) & 9.043 & 9.003 & 0.036 & 1.121 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, uniform span ($\mathrm{EFG}_{\max}$, det.) & 24.887 & 24.891 & 0.104 & 0.043 \\
\midrule
PFA EOM-8, full-frozen Volterra $F_0 W_0$ ($\tau_G=5\;\mathrm{fs}$) & 62.915 & 63.466 & 0.313 & 1.760 \\
PFA EOM-8, full-frozen Volterra $F_0 W_0$ ($\tau_G=3\;\mathrm{fs}$) & 194.717 & 193.944 & 0.989 & 0.781 \\
PFA EOM-8, full-frozen Volterra $F_0 W_0$ ($\tau_E=5\;\mathrm{fs}$) & 46.115 & 45.843 & 0.232 & 1.170 \\
PFA EOM-8, full-frozen Volterra $F_0 W_0$ (mode-sel.\ $5\;\mathrm{fs}$) & 87.523 & 87.638 & 0.439 & 0.263 \\
\midrule
PFA EOM-8, Reg.~A $\alpha{=}10\%$ + \texttt{Dip16} (4t, abs.) & 2.353 & 2.369 & 0.010 & 1.561 \\
PFA EOM-8, Reg.~A $\alpha{=}10\%$ + $4\times 4$ EFG-4 (abs.)$^\star$ & 1.669 & 1.664 & 0.003 & 1.481 \\
Formamide EOM-8, Reg.~A $\alpha{=}10\%$ + \texttt{Dip16} (6t, abs.) & 3.791 & 3.794 & 0.018 & 0.180 \\
Formamide EOM-8, Reg.~A $\alpha{=}10\%$ + $4\times 4$ \texttt{hyb\_opt} (abs.)$^\star$ & 2.238 & 2.239 & 0.005 & 0.265 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, Reg.~A $\alpha{=}10\%$ + \texttt{Dip16} (6t, abs.) & 2.457 & 2.443 & 0.007 & 2.103 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, Reg.~A $\alpha{=}10\%$ + $4\times 4$ \texttt{hyb\_opt} (abs.)$^\star$ & 2.143 & 2.142 & 0.003 & 0.131 \\
PFA EOM-8, Reg.~A $\alpha{=}20\%$ + \texttt{Dip16} (4t, abs.) & 3.994 & 3.983 & 0.018 & 0.641 \\
PFA EOM-8, Reg.~A $\alpha{=}20\%$ + $4\times 4$ EFG-4 (abs.)$^\star$ & 2.115 & 2.112 & 0.004 & 0.514 \\
Formamide EOM-8, Reg.~A $\alpha{=}20\%$ + \texttt{Dip16} (6t, abs.) & 5.477 & 5.450 & 0.027 & 0.986 \\
Formamide EOM-8, Reg.~A $\alpha{=}20\%$ + $4\times 4$ hybrid (abs.) & 2.587 & 2.586 & 0.011 & 0.079 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, Reg.~A $\alpha{=}20\%$ + \texttt{Dip16} (6t, abs.) & 3.478 & 3.502 & 0.013 & 1.885 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, Reg.~A $\alpha{=}20\%$ + $4\times 4$ \texttt{hyb\_opt} (abs.)$^\star$ & 2.589 & 2.592 & 0.004 & 0.703 \\
\midrule
PFA EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}25\%$ + \texttt{Dip16} (4t) & 4.734 & 4.743 & 0.018 & 0.542 \\
PFA EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}25\%$ + $4\times 4$ \texttt{hyb\_opt} (\texttt{ch4}) & 4.285 & 4.311 & 0.019 & 1.367 \\
PFA EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}25\%$ + $4\times 4$ EFG-4 (abs.) & 3.256 & 3.267 & 0.011 & 0.984 \\
Formamide EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}25\%$ + \texttt{Dip16} (6t) & 8.515 & 8.470 & 0.043 & 1.040 \\
Formamide EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}25\%$ + $4\times 4$ \texttt{hyb\_opt} (\texttt{ch4}) & 3.325 & 3.337 & 0.014 & 0.856 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}25\%$ + \texttt{Dip16} (6t) & 13.001 & 13.061 & 0.051 & 1.167 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}25\%$ + \texttt{hyb\_opt} (\texttt{ch5}) & 7.527 & 7.570 & 0.031 & 1.390 \\
PFA EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}50\%$ + \texttt{Dip16} (4t) & 6.414 & 6.447 & 0.026 & 1.319 \\
PFA EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}50\%$ + $4\times 4$ EFG-4 (abs.) & 4.014 & 4.008 & 0.013 & 0.420 \\
Formamide EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}50\%$ + \texttt{Dip16} (6t) & 8.212 & 8.227 & 0.042 & 0.359 \\
Formamide EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}50\%$ + $4\times 4$ \texttt{hyb\_opt} (\texttt{ch4}) & 3.210 & 3.208 & 0.014 & 0.127 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}50\%$ + \texttt{Dip16} (6t) & 16.390 & 16.349 & 0.069 & 0.604 \\
\textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ EOM-8, Exact Reg.~B $f_{\mathrm{mult}}{=}50\%$ + \texttt{hyb\_opt} (\texttt{ch5}) & 8.222 & 8.265 & 0.036 & 1.207 \\
\midrule
PFA EOM-8, \texttt{viewY\_8t}, $g{=}350\;\mathrm{as}$, $25\;\mathrm{as}$ \texttt{per\_center} & 23.471 & 23.680 & 0.170 & 1.227 \\
PFA EOM-8, \texttt{hybrid4}, $g{=}350\;\mathrm{as}$, $25\;\mathrm{as}$ \texttt{per\_center} & 11.498 & 11.472 & 0.050 & 0.514 \\
PFA EOM-8, 3D $\mathrm{SO}(3)$ $\pm 30^\circ$, $K_{\mathrm{ens}}=16$ & 21.731 & 21.520 & 0.159 & 1.329 \\
PFA PBE-16, 3D $\mathrm{SO}(3)$ $\pm 30^\circ$, $K_{\mathrm{ens}}=16$ & 65.418 & 65.507 & 0.434 & 0.204 \\
\bottomrule
\end{tabular}}
\end{table}

\clearpage
\begin{table}[!t]
\caption{Complete $16$-row summary of independently continuously optimized $K_t=4$ prior-band sampling schedules on $[1.25,2.00]\;\mathrm{fs}$ ($\eta=10^{-4}$) across all eight design criteria on both spectral bands. On $[4.5,9.5]\;\mathrm{eV}$, uniform span $\Delta t=0.25\;\mathrm{fs}$ hits an exact half-cycle blind spot at $E^*=h/(2\Delta t)=8.271335\;\mathrm{eV}$ ($|A_{\mathbf{t}}(2\omega^*)|=1$), so analytical $\SQIC=-\infty$ (finite $241$-point energy-grid evaluation yields $8.31$).}
\label{tab:S4}
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccc@{}}
\toprule
Criterion & Band (eV) & Optimized timestamps (fs) & $\mathcal{I}_{\mathrm{Slep}}$ (nats) & $\SQIC$ (nats) & $\max|A(2\omega)|$ & Pair Fisher \\
\midrule
Uniform span & $[4.0,7.5]$ & $[2.000, 1.750, 1.500, 1.250]$ & 16.90 & 16.40 & 0.798 & $-4.40$ \\
Band-opt.\ uniform (Slepian) & $[4.0,7.5]$ & $[2.000, 1.793, 1.586, 1.379]$ & 17.24 & 17.21 & 0.272 & $-3.92$ \\
Band-opt.\ uniform (SQIC) & $[4.0,7.5]$ & $[2.000, 1.793, 1.586, 1.379]$ & 17.24 & 17.21 & 0.272 & $-3.92$ \\
Pure Slepian MI & $[4.0,7.5]$ & $[2.000, 1.846, 1.404, 1.250]$ & 17.79 & 17.63 & 0.526 & $-3.21$ \\
Slepian A-opt & $[4.0,7.5]$ & $[2.000, 1.845, 1.405, 1.250]$ & 17.79 & 17.63 & 0.524 & $-3.21$ \\
Bolzonello Pair-Fisher & $[4.0,7.5]$ & $[2.000, 1.846, 1.404, 1.250]$ & 17.79 & 17.63 & 0.525 & $-3.21$ \\
Pure Quadrature & $[4.0,7.5]$ & $[2.000, 1.851, 1.771, 1.622]$ & 15.74 & 15.73 & 0.110 & $-5.31$ \\
Full SQIC & $[4.0,7.5]$ & $[2.000, 1.834, 1.416, 1.250]$ & 17.78 & 17.64 & 0.490 & $-3.22$ \\
\midrule
Uniform span & $[4.5,9.5]$ & $[2.000, 1.750, 1.500, 1.250]$ & 16.07 & $-\infty$ (grid: $8.31$) & 1.000 & $-5.78$ \\
Band-opt.\ uniform (Slepian) & $[4.5,9.5]$ & $[2.000, 1.831, 1.662, 1.493]$ & 17.51 & 17.47 & 0.272 & $-3.68$ \\
Band-opt.\ uniform (SQIC) & $[4.5,9.5]$ & $[2.000, 1.831, 1.662, 1.493]$ & 17.51 & 17.47 & 0.272 & $-3.68$ \\
Pure Slepian MI & $[4.5,9.5]$ & $[2.000, 1.856, 1.394, 1.250]$ & 18.31 & 18.23 & 0.376 & $-2.64$ \\
Slepian A-opt & $[4.5,9.5]$ & $[2.000, 1.858, 1.392, 1.250]$ & 18.31 & 18.23 & 0.368 & $-2.64$ \\
Bolzonello Pair-Fisher & $[4.5,9.5]$ & $[2.000, 1.864, 1.386, 1.250]$ & 18.30 & 18.25 & 0.322 & $-2.63$ \\
Pure Quadrature & $[4.5,9.5]$ & $[2.000, 1.880, 1.802, 1.683]$ & 16.23 & 16.22 & 0.149 & $-4.87$ \\
Full SQIC & $[4.5,9.5]$ & $[2.000, 1.868, 1.382, 1.250]$ & 18.29 & 18.25 & 0.291 & $-2.63$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{table}[!htbp]
\caption{Certified open-channel discrete integer-shot allocations at $C_{\mathrm{tot}}=32$ (para-fluoroaniline EOM-8, paired timestamps $[2.000,1.868,1.382,1.250]\;\mathrm{fs}$), certified within numerical solver tolerance ($\mathrm{gap}\le 0.0010$ RMSE percentage points open pool; $\le 0.00145$ pp restricted channels; $<0.00005$ pp where displayed as $0.0000$). Open-pool $[\mathrm{LB},\mathrm{UB}]$ intervals are \emph{outward-rounded} to three decimals ($\lfloor\mathrm{LB}\rfloor_3$, $\lceil\mathrm{UB}\rceil_3$) so every displayed interval rigorously encloses the exact solver bounds. Open pool covers all $8$ channels under fixed absolute noise and all $6$ physically active channels $[\mu_x,\mu_y,\mu_z,q_{xx-yy},q_{zz},q_{xz}]$ under proportional $1\%$ noise. Explicit $16$-integer \texttt{ch4} shot vectors follow $[\mu_x,\mu_y,\mu_z,q_{zz}]$ across the $4$ timestamps.}
\label{tab:S5}
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccl@{}}
\toprule
Noise Model & $\kappa$ & \texttt{ch6\_max} (\%) & \texttt{ch4\_cmp} (\%) & Open Pool $[\mathrm{LB},\mathrm{UB}]$ (\%) & Gap (pp) & Open shots $(\mu_x,\mu_z,q_{xx-yy},q_{zz},q_{xz})$ & Certified \texttt{ch4\_cmp} 16-slot shot vector \\
\midrule
Rel.\ 1\% & 1 & 1.736 & 1.192 & \textbf{[0.908, 0.910]} & 0.0010 & $(4,8,7,13,0)$ & $[4,0,2,2;\;5,0,0,3;\;4,0,1,3;\;4,0,1,3]$ \\
Rel.\ 1\% & 2 & 2.045 & 1.352 & \textbf{[1.096, 1.098]} & 0.0010 & $(3,11,4,5,0)$ & $[4,0,2,1;\;3,0,1,2;\;4,0,1,2;\;3,0,2,1]$ \\
Rel.\ 1\% & 4 & 2.353 & 1.537 & \textbf{[1.377, 1.379]} & 0.0006 & $(3,9,2,3,0)$ & $[3,0,2,1;\;3,0,0,1;\;3,0,1,1;\;3,0,1,1]$ \\
Rel.\ 1\% & 8 & 2.556 & 1.881 & \textbf{[1.879, 1.881]} & 0.0010 & $(9,7,0,2,0)$ & $[3,0,2,0;\;2,0,1,1;\;2,0,2,1;\;2,0,2,0]$ \\
Rel.\ 1\% & 16 & 2.556 & 2.556 & [2.555, 2.557] & 0.0009 & $(12,20,0,0,0)$ & $[3,0,4,0;\;3,0,6,0;\;3,0,6,0;\;3,0,4,0]$ \\
Rel.\ 1\% & 32 & 2.556 & 2.556 & [2.555, 2.557] & 0.0009 & $(12,20,0,0,0)$ & $[3,0,4,0;\;3,0,6,0;\;3,0,6,0;\;3,0,4,0]$ \\
\midrule
Fixed abs. & 1 & 2.661 & 1.506 & \textbf{[1.297, 1.299]} & 0.0008 & $(4,0,0,22,6)$ & $[4,0,0,4;\;4,0,0,4;\;4,0,0,4;\;4,0,0,4]$ \\
Fixed abs. & 2 & 3.256 & 1.811 & \textbf{[1.709, 1.711]} & 0.0007 & $(8,0,0,10,2)$ & $[3,0,0,2;\;3,0,0,3;\;3,0,0,3;\;3,0,0,2]$ \\
Fixed abs. & 4 & 4.086 & 2.259 & \textbf{[2.146, 2.147]} & 0.0004 & $(12,0,0,4,1)$ & $[3,0,0,1;\;3,0,0,2;\;3,0,0,1;\;3,0,0,1]$ \\
Fixed abs. & 8 & 6.046 & 3.813 & \textbf{[3.812, 3.813]} & 0.0000 & $(4,4,0,3,0)$ & $[1,0,0,1;\;1,0,0,1;\;1,0,0,1;\;1,0,4,0]$ \\
Fixed abs. & 16 & 7.331 & 6.544 & \textbf{[6.543, 6.544]} & 0.0000 & $(4,12,0,1,0)$ & $[1,0,5,0;\;1,0,0,1;\;1,0,6,0;\;1,0,1,0]$ \\
Fixed abs. & 32 & 7.331 & 7.331 & [7.329, 7.331] & 0.0009 & $(4,28,0,0,0)$ & $[1,0,7,0;\;1,0,7,0;\;1,0,7,0;\;1,0,7,0]$ \\
\bottomrule
\end{tabular}}
\end{table}

\clearpage
\section{Reproducibility Specifications and Frozen Model Parameters}

To make every numerical result independently reproducible from the archived AO matrices and transition densities without ambiguity, Table~\ref{tab:S6} compiles the exact candidate timestamps, integer shot vectors, PFA local-frame EFG rotation $L_f$, 18-point source invariants, noise-floor calibration definitions, and archive manifest paths.

\begin{table}[!h]
\caption{Complete reproducibility parameters for all primary benchmarks, integer shot vectors, operator frame transformations, and noise-floor calibrations.}
\label{tab:S6}
\centering
\scriptsize
\renewcommand{\arraystretch}{0.90}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{16.2cm}@{}}
\toprule
Specification & Exact Frozen Definition / Numerical Value \\
\midrule
Candidate timestamp grids (fs) &
$\mathbf{t}_2=[2.000000, 1.852297]$;
$\mathbf{t}_4=[2.000000, 1.867643, 1.382357, 1.250000]$;
$\mathbf{t}_6=[2.000000, 1.877088, 1.705830, 1.544170, 1.372913, 1.250000]$;
$\mathbf{t}_8=[2.000000, 1.921028, 1.807162, 1.688470, 1.561529, 1.442838, 1.328972, 1.250000]$;
$\mathbf{t}_{14}=\mathbf{t}_4\cup\mathbf{t}_6\cup\mathbf{t}_8$ ($14$ distinct timestamps, min spacing $9.444\;\mathrm{as}$). \\
18-point external source &
Neutral compensated multipole cluster ($18$ point charges, $\sum q_p=0$, $\sum |q_p|=0.02\,e$); min source--atom / source--N distances: PFA $6.614/16.369\;\mathrm{bohr}$, formamide $9.668/13.858\;\mathrm{bohr}$, \textit{gauche}-$\mathrm{CH}_2\mathrm{FNH}_2$ $9.729/13.992\;\mathrm{bohr}$ (exact coordinates and charges are provided in the companion data archive). \\
PFA EFG local-frame rotation $L_f$ &
Applied to the traceless $^{14}\mathrm{N}$ EFG tensor $Q_{\mathrm{loc}}=L_f^\top Q_{\mathrm{lab}} L_f$ (while $\bm{\mu}$ remains in the lab frame; formamide and \textit{gauche} use the lab frame for both):
$L_f=\begin{pmatrix}-0.972882 & -0.053420 & 0.225051 \\ -0.116087 & 0.954320 & -0.275311 \\ -0.200063 & -0.293971 & -0.934642\end{pmatrix}$. \\
Bare $^{14}\mathrm{N}$ force \& time averaging &
$\hat{\mathbf{F}}_N = +Z_{\mathrm{N}}\nabla_{\mathbf{R}_{\mathrm{N}}}|\mathbf{r}-\mathbf{R}_{\mathrm{N}}|^{-1} = -Z_{\mathrm{N}}\nabla_{\mathbf{r}}|\mathbf{r}-\mathbf{R}_{\mathrm{N}}|^{-1} = Z_{\mathrm{N}}(\mathbf{r}-\mathbf{R}_{\mathrm{N}})/|\mathbf{r}-\mathbf{R}_{\mathrm{N}}|^3$ ($Z_{\mathrm{N}}=7$; PySCF \texttt{int1e\_iprinv} constructs $Z_{\mathrm{N}}(\mathrm{ip}+\mathrm{ip}^\top)$ with this exact sign, verified on formamide \texttt{force\_N\_ao[0,37,37]}$\,=-1.0723756$); future-force Gram matrix $G_{\mathrm{tar}}=\frac{1}{T_2-T_1}\int_{T_1}^{T_2}\mathbf{F}(t)^\top\mathbf{F}(t)\,dt$ over $[12,30]\;\mathrm{fs}$ (Model~I, $3601$-pt Simpson / verified against $240$-pt Gauss--Legendre) and $[2.2,5.0]\;\mathrm{fs}$ (Model~II, $64$-pt Gauss--Legendre). \\
Model~I per-class absolute noise &
Single-drive $\sigma_\mu^{\mathrm{abs}}=0.01\max_{a}\overline{\mathrm{RMS}}(\mu_a)$, $\sigma_q^{\mathrm{abs}}=0.01\max_{m}\overline{\mathrm{RMS}}(q_m)$ averaged over $16$ uniform timestamps on $[1.25,2.00]\;\mathrm{fs}$ ($50\;\mathrm{as}$ boxcar; pure EFG-4 selects the $4$ of $5$ EFG components with largest $16$-point mean RMS): EOM-8 class max RMS (dipole a.u.\ / normalized EFG Hz): PFA $2.797\times 10^{-4}$ / $124.99$; formamide $8.940\times 10^{-5}$ / $135.66$; \textit{gauche} $4.750\times 10^{-6}$ / $17.48$ (in Regime~B, per-class $1\%$ floors rescale to the full dual-drive signal at each prior $f_{\mathrm{mult}}$). \\
Model~II dual noise calibrations &
Point-sampled (no boxcar) on the $1.5\;\mathrm{fs}$ $K_{\mathrm{eff}}=27$ orthonormal pulse basis, with both floors calibrated on undamped $\mathbf{t}_4$ (reused across $4\mathrm{t}/6\mathrm{t}/8\mathrm{t}/14\mathrm{t}$ sampling grids in Fig.~1(c)): \textbf{II(a)} $1\%$ of per-class-maximum undamped RMS across $\mathbf{t}_4$ (used in Fig.~1(c) and sensitivity check in Fig.~7(b)); \textbf{II(b)} $1\%$ of each slot's own undamped RMS held fixed as $\tau$ varies (used in Fig.~7(b) primary bars and Table~S3 rows~13--16; PFA $\tau_G=5/3\;\mathrm{fs}$ calibrated $1.14\%/2.07\%$ [II(b)] vs.\ $2.28\%/3.64\%$ [II(a)], frozen $62.92\%/194.72\%$ vs.\ $62.13\%/191.43\%$). \\
Fig.~6 stress-test specs &
Auxiliary $134$-dim PFA basis ($3601$-pt equal-weight force average), $50\;\mathrm{as}$ boxcar, $1\%$ floor fixed once at $0\;\mathrm{as}$ extra gate, unweighted, aligned; minimax timestamps (e.g., $4\mathrm{t}=[2.000000,1.834358,1.415642,1.250000]\;\mathrm{fs}$); \texttt{hybrid4} uses unweighted $q_{xx-yy}$; \texttt{radiation\_6t} (\texttt{111 111 110 111 111 110}) and \texttt{viewY\_8t} multiply amplitude by $(E/5.85\;\mathrm{eV})^2$ across panels (a--c); $\pm 1\;\mathrm{as}$ two 8-readout clock groups in (a), per-timestamp clocks in (b) text, $8{,}000\times 16$ $\mathrm{SO}(3)$ MC draws per model in (c). \\
Headline integer shot vectors ($B=16$) &
Fig.~4(a) fixed 6t dipole: $[111;\;111;\;011;\;011;\;111;\;111]$ ($16$ active slots, $r=16$ PFA/\textit{gauche}, $r=14$ formamide).
Fig.~1(b) \textit{gauche} 6t repeat: $[111;\;111;\;020;\;020;\;111;\;111]$ ($r=14$, $4.741\%$ nl, $7.599\%$ noisy); 8t 3-axis full-rank: $[011;\;111;\;100;\;011;\;011;\;100;\;111;\;011]$ ($r=16$, $0\%$ nl, $6.391\%$ noisy).
Fig.~1(c) short $1.5\;\mathrm{fs}$ \textit{gauche} 4t B\&B dipole: $[222;\;222;\;110;\;110]$ ($3.093\%$); 8t archived integer dipole ($2.88411\%$, $24$ slots grouped by $t$ as $x,y,z$): $[102;\;201;\;021;\;020;\;000;\;100;\;110;\;110]$ (nearby feasible vector yields $2.88232\%$); 8t integer hybrid ($2.69962\%$, $32$ slots grouped by $t$ as $x,y,z,q_{xy}$): $[0020;\;2012;\;1201;\;0200;\;0000;\;0000;\;0100;\;1100]$. \\
Archive \& dependency index &
\texttt{Paper1\_manifest.json} indexes the manuscript sources, figures, and verification script (\texttt{verify\_manuscript\_numbers.py}) with SHA-256 checksums. End-to-end numerical reproduction relies on the companion electronic-structure and response-matrix data archive bundled alongside the manuscript. \\
\bottomrule
\end{tabular}}
\end{table}

\clearpage

\clearpage
\endgroup

\bibliographystyle{unsrtnat}
\bibliography{references}

\clearpage
\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25592859}.
\end{document}